\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,mathrsfs,microtype,amsmath,amssymb,mathtools,amsthm}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=13pt,footskip=25pt]{geometry}
\usepackage{booktabs,array,enumitem,xcolor,fancyhdr,titlesec,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\input{glyphtounicode}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\definecolor{ink}{HTML}{163348}
\definecolor{teal}{HTML}{006B69}
\definecolor{muted}{HTML}{455C68}
\definecolor{warm}{HTML}{944822}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdfauthor={Rui Hao},pdftitle={Cyclic covers and extension of doubly periodic singular heat flows}}
\fancypagestyle{opening}{\fancyhead{}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.6em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{15pt plus 4pt minus 1pt}{7pt}
\titlespacing*{\subsection}{0pt}{11pt plus 2pt minus 1pt}{5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F_p}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cV}{\mathcal V}
\newcommand{\cU}{\mathcal U}

\newcommand{\cT}{\mathcal T}
\newcommand{\tH}{\widehat H}
\newcommand{\bock}{\mathfrak b}
\newcommand{\ts}{\mathfrak t}
\newcommand{\all}{\mathrm{all}}
\newcommand{\con}{\mathrm{conn}}
\newcommand{\kst}{k_{\star}}
\newcommand{\ol}{\overline}

\DeclareMathOperator{\Conf}{Conf}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Ind}{Ind}

\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\Stab}{Stab}

\newcommand{\rightsnotice}{No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.}
\newcommand{\rightsblock}{\par\smallskip\noindent
  {\footnotesize\sffamily\color{muted}\textbf{Rights notice.}\enspace\rightsnotice\par}}
\newcommand{\byline}{{\large Rui Hao\par}\smallskip
  {\small\color{muted}27 December 2026\par}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=2.1em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=1.5pt,topsep=4pt}

\newcommand{\runningtitle}{Cyclic covers of singular heat flows}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\small\sffamily\color{teal}\bfseries ANALYSIS AND TOPOLOGY\par}
\vspace{10pt}
{\LARGE\bfseries\color{ink}Cyclic covers and extension of doubly\\[3pt]
periodic singular heat flows\par}
\vspace{10pt}
\byline
\end{center}

\begin{abstract}
Consider the absorption equation on a three-dimensional ball with a positive
constant boundary value and strong moving point singularities. One period is time.
A second, external period completes a regular action of
\(G=\mathbb F_p^2\) on \(p^2\) singularities, where \(p\) is an odd prime.
Suppose a family on \(S^k\), \(k\ge2\), extends over \(D^{k+1}\) on
each cyclic cover of degree \(p\). We ask when it extends over the
original periods. On a specified component,
for \(1<q<3\), the first failure for the background occurs in degree
\(p^2+2p-5\). The simultaneous restriction kernel there is \(\mathbb F_p^p\).
At that degree the same group occurs with one additional returning
singularity, and forgetting this point induces an isomorphism of kernels.
For each class in the kernel, any three covers admit comparisons that
bound on any one prescribed component of their triple overlap. Requiring the same three comparisons
to bound on two components detects zero. We recover all \(p\) coordinates
from the two boundary spheres and characterize which prescribed projections
are realizable. The proof uses the integral change of root in configuration
space, a stable homotopy class of order \(p\), and an obstruction calculation
for actual relative homotopies.
\end{abstract}
\rightsblock

\section{The extension problem}\label{sec:main}
A periodic family with moving singularities can be pulled back to a longer
period. A filling on the longer period need not descend. With two independent
periods there are several intermediate covers, and even the simultaneous
vanishing of their obstruction classes leaves a question about the
comparisons between fillings. We study this question with the entire
boundary family fixed. The interior of a filling may move every singularity.

Let \(p\) be an odd prime and put
\[
 F=\F,\qquad n=p^2,\qquad G=F^2,\qquad
 \Lambda=\Z^2,\qquad \kst=n+2p-5 .
\]
Use the ordered coordinates \((t,s)\) for time and the external parameter.
Let \(\rho:\Lambda\to G\) be reduction modulo \(p\). For \(U\le G\) write
\[
 \Lambda_U=\rho^{-1}U,\qquad B_U=\R^2/\Lambda_U,\qquad
 B=B_G,\qquad B_0=\R^2/p\Lambda .
\]
The \(p+1\) lines \(H\) in \(G\) form a set \(\cL\). Each \(B_H\to B\) is a
cyclic cover of degree \(p\). The cover \(B_0\) labels every point.

\subsection{Solutions, labels and base family}
Fix \(D=B_4(0)\subset\R^3\), \(b_\partial>0\) and \(1<q<3\).
At every fixed \(s\) consider nonnegative classical solutions off the
specified trajectories of
\begin{equation}\label{eq:pde}
 u_t-\Delta u+u^q=0,\qquad u|_{\partial D}=b_\partial .
\end{equation}
The points are distinct, lie in the interior and move continuously.
Local ordered lifts are Lipschitz in \(t\) for each motion.
At each trajectory require, uniformly in time for \(r=|x-\gamma(t)|\),
\begin{equation}\label{eq:profile}
 \lim_{r\downarrow0} r^\alpha u(x,t)=c_q,\qquad
 \alpha=\frac{2}{q-1},\qquad c_q=[\alpha(\alpha-1)]^{1/(q-1)} .
\end{equation}
The topology on solutions is
uniform convergence of \(V=(1+u)^{-1}\), extended by zero at the points,
on the closed spatial ball and the compact parameter base. On motions
use the uniform distance obtained by the best matching of the points
at each parameter. We impose no common Lipschitz bound on a family.

For an index set \(A\) let \(X_A=\Conf_A(D)\) denote the ordered configuration
space. The background labels form \(G\) with its translation action. A
returning point, when present, has the fixed label \(*\). Write
\(X=X_G\) and \(X^+=X_{G\sqcup\{*\}}\). The relabelling convention is
\((gP)_a=P_{a-g}\) on the background. We use the simultaneous quotient
\[
             (b,P)\sim(b+\lambda,\rho(\lambda)P)
            \qquad(\lambda\in\Lambda_U).
\]
In particular a sheet with name \(g+H\) at \(b\) is represented physically
by \(b-\widetilde g\), where \(\rho(\widetilde g)=g\).
This sign will enter the comparison formula.

Let \(e_i=(\cos(2\pi i/p),\sin(2\pi i/p),0)\), let \(e_z\) be the upward
unit vector, and let \(Q_t\) rotate through \(2\pi t/p\) about the vertical
axis. Use the following reference motion \(\beta\), whose last point
is omitted for the background.
\begin{equation}\label{eq:beta}
 \theta_j=\frac{2\pi}{p}(s+j-\tfrac12),\qquad
 P^0_{-i,-j}=Q_t\big((1+\tfrac14\cos\theta_j)e_i+
             \tfrac14\sin\theta_j\,e_z\big),\qquad O=\tfrac52e_z .
\end{equation}
Write \(\cP_U,\cQ_U\) for the path components of the solutions on
\(B_U\) containing the reference solutions for the background and the
full family, respectively. These solutions are obtained by solving
\eqref{eq:pde} for \eqref{eq:beta} and serve as basepoints. Omit the
subscript \(G\). The zero set of \(V\) gives an unordered motion. The
labels in \eqref{eq:beta} determine its lift along every based sphere of
degree at least two and along the relative parameter cells used below.
We will use the simultaneous quotient to describe these lifted problems.
Section~\ref{sec:analytic} justifies this passage.

\subsection{Main results}
For \(k\ge2\), a filling of a given based map \(\xi:S^k\to\cQ\) is a map of \(D^{k+1}\) to
the same solution space with restriction exactly \(\xi\). The definition
for \(\cP\) is identical. Write
\[
 J_k(\mathcal E)=\ker\!\left(\pi_k\mathcal E\longrightarrow
         \prod_{H\in\cL}\pi_k\mathcal E_H\right),
       \qquad \mathcal E=\cP,\cQ .
\]
Each restriction in this definition may use its own filling.
On \(B\) the returning point is the unique point fixed by both
monodromies. Let \(\mathfrak f:\cQ\to\cP\) forget it and solve
the equation again with the remaining motion.

\begin{theorem}[First failures]\label{thm:range}
For \(2\le k\le\kst\) the simultaneous restriction kernels are
\[
\begin{array}{c|ccc}
 & k=n-1 & k=\kst & \text{other degrees in the range}\\ \hline
 J_k(\cP)&0& F^p &0\\
 J_k(\cQ)&F^p& F^p&0
\end{array}
\]
At \(k=\kst\), \(\mathfrak f_*:J_k(\cQ)\to J_k(\cP)\) is an isomorphism.
Each kernel class in this degree has a representative whose singularity
motion agrees with \eqref{eq:beta} outside a small disc in \(B\).
Its coefficient uses all \(n\) background labels and vanishes under
every proper background deletion. Deleting the restored returning point
recovers the background class. No support assertion is made for the
difference of the heat fields.
\end{theorem}

To compare fillings, fix distinct directions \(i,j,l\), with lines
\(H_i,H_j,H_l\). The product of any two distinct covers over \(B\) is
\(B_0\). A comparison is a homotopy between the two pulled-back fillings
over this product, relative to the given sphere. Its reverse is the
opposite path. The triple product has \(p\) connected components, called
branches. Each branch maps isomorphically to each pair product.
On one branch the three comparisons form the boundary of a parameter
triangle. To bound there means to extend them over that triangle,
continuously over the branch and relative to the given sphere.
The interiors on different branches may be chosen independently.

\begin{theorem}[Shared comparisons]\label{thm:comparison}
Let \(k=\kst\) and let the input be in either solution space.
The table gives the classes admitting the indicated data.
\begin{center}
\begin{tabular}{@{}p{.76\linewidth}c@{}}
\toprule
Data required over the covers & Kernel \\ \midrule
A filling on every line cover & \(F^p\)\\
Fillings on two distinct line covers and one comparison & \(F^p\)\\
Three fillings and three comparisons bounding on a prescribed branch
& \(F^p\)\\
The same three fillings and comparisons bounding on two prescribed
distinct branches & \(0\)\\
Fillings on every line and comparisons on a connected graph of all lines
& \(0\)\\
The same graph test with a disconnected graph & \(F^p\)\\
\bottomrule
\end{tabular}
\end{center}
Every nonzero kernel displayed here equals \(J_k\). For an input with
all line restrictions zero, the original filling problem and the
background filling problem are therefore equivalent. A connected graph
test needs at least \(p\) edges, with equality precisely for a tree.
\end{theorem}

The tests quantify over the comparisons as well as the fillings.
Even for the zero input a prescribed triple of comparisons can fail on
every branch while all its projected boundary classes vanish.
Section~\ref{sec:profiles} gives an example where two fixed comparisons
force pairwise different third comparisons on the \(p\) branches.

\begin{theorem}[Recovery]\label{thm:recover}
Use \(k=\kst\). Fix a nonzero generator \(h_a\) of each of the three
lines. Put \(c_i=\det(h_j,h_l)\) and define \(c_j,c_l\) cyclically.
Use the branch coordinates of \eqref{eq:number}.
Given three fillings and the same three comparisons on branches
\(s_0\ne t_0\), form the projected
boundary sphere classes \(\ol R(s_0),\ol R(t_0)\) in \(M_G\) as in
Section~\ref{sec:discs}, where
\[
 A_\Z=(\pi_n X)^{\all},\qquad M=A_\Z/pA_\Z
\]
and the subscript denotes coinvariants. Here full support, denoted
by \(\all\), means vanishing after every one-label deletion.
Identify the two kernels in degree \(\kst\) with the integral transfer
kernel \(K_p\cong F^p\) of Section~\ref{sec:bottom}, using a fixed
order-\(p\) stable generator. The maps \(\Theta_{H_i}\) of
\eqref{eq:Theta} recover the original class by
\begin{equation}\label{eq:recovery}
 x=-\frac{\Theta_{H_i}\big(\ol R(t_0)-\ol R(s_0)\big)}
              {(t_0-s_0)c_i}.
\end{equation}
Any of the three internal directions gives all \(p\) coordinates.
The formula uses only the triangle boundaries. It requires no choice
of an interior.
\end{theorem}

When \(p=3\), the background first fails in degree \(10\), with \(27\)
classes including zero. The \(27\) classes in degree \(8\) for the
full family arise from the returning point. In degree \(9\) both
restriction kernels vanish. The obstruction to descent of compatible
full-family tables takes values in \(\mathbb F_3^3\). This group has
\(27\) elements, and every nonzero element has order \(3\).
Appendix~\ref{app:tables} treats this distinction in all odd characteristics.

\subsection{Plan and relation to earlier work}
Takahashi and Yanagida \cite{TY} studied time-dependent singularities
for semilinear absorption. Takahashi and Yamamoto \cite{TYam} treated
moving singular sets in the whole space. Their threshold in codimension
three is \(3\). Here the correspondence with motions must hold on a bounded
domain, with periodic time and for relative families in the uniform metric
on \(V\). In particular, individual Lipschitz constants in a convergent
family can be unbounded. Section~\ref{sec:analytic} proves continuity
in both directions under these conditions. The
configuration-space fibration \cite{FN}, the decomposition of homotopy
groups of wedges \cite{Hilton}, and tensor words in loop homology
\cite{James} then give the coefficient systems. Their translation actions
depend on changing the distinguished root.

Sections~\ref{sec:sections}--\ref{sec:range} compute the simultaneous
kernel. Appendices~\ref{app:lie} and \ref{app:weights} supply the integral
module calculations. Sections~\ref{sec:discs}--\ref{sec:profiles} pass
from fillings to extensions of the period group and back to actual
homotopies. The finite calculation uses the integral period group before
any projection. The reverse construction has a three-dimensional
obstruction even for a graph of comparisons. A reflection controls this
obstruction. The separate computational supplement describes exact
finite checks and their limits.

\section{Moving points and periodic solutions}\label{sec:analytic}

\begin{proposition}\label{prop:analytic}
For the motions of Section~\ref{sec:main}, solving \eqref{eq:pde}
with \eqref{eq:profile} and taking the zero set of \(V\) are inverse
continuous operations. They commute with the period identifications and
with pullback in all auxiliary parameters. Continuous configuration data
can be used for the extension and comparison problems, relative to given
admissible boundary data.
\end{proposition}

\begin{proof}
We first work with a fixed time period \(T\) and a fixed unordered motion.
A permutation after one period is allowed.

\smallskip\noindent\emph{Existence and uniqueness.}
For a smooth motion with speed bounded by \(M_0\) and separation from the
wall and from other points at least \(\delta\), choose \(A_0>0\) with
\[
 A_0^{-1}<\delta/4,\qquad
 2(\alpha-1)A_0>(2\alpha-1)M_0 .
\]
Inside the tube \(r\le A_0^{-1}\) use
\(v_\pm=c_qr^{-\alpha}(1\pm A_0r)\). The radial Laplacian in dimension
three, convexity for the upper sign and
\((1-z)^q\le1-z\) for \(0\le z\le1\) give
\[
 \pm(-\Delta v_\pm+v_\pm^q)\ge
       2c_q(\alpha-1)A_0 r^{-\alpha-1},\qquad
 |\partial_t v_\pm|\le c_q(2\alpha-1)M_0 r^{-\alpha-1}.
\]
The lower barrier vanishes on the outside of its tube. Extend each
upper expression throughout the punctured domain and add them and a
positive constant. Off each tube the negative part of its residual is
bounded. Superadditivity of the power permits one constant to cover
the sum of these bounds and the wall value.

Excise the tubes \(r<\epsilon<A_0^{-1}\) and set the inner boundary
value equal to \(c_q\epsilon^{-\alpha}\). For \(K\) bounding all
boundary values and \(\lambda>qK^{q-1}\) iterate from zero by
\[
 (\partial_t-\Delta+\lambda)u_{j+1}
                 =\lambda u_j-u_j^q
\]
with the fixed boundary values. For the linear problem, a flow with
cutoff translations near the tubes reduces the initial-boundary problem
to a smooth fixed domain. Use linear Dirichlet theory and local
parabolic estimates as in \cite{Lieberman}. In physical coordinates
the difference of two evolutions contracts by \(e^{-\lambda T}\) in
the uniform norm over one period. The final domain equals the initial
one, so the time map has a unique periodic fixed point. Comparison gives
an increasing sequence bounded by \(K\), and regularity gives the
nonlinear periodic solution. Comparison with the two tube barriers,
followed by compactness as \(\epsilon\downarrow0\), gives a solution
with \(u=c_qr^{-\alpha}(1+O(r))\). The other upper terms are uniformly
bounded in this tube, and their contribution to \(r^\alpha u\) is
\(O(r^\alpha)\).
For uniqueness compare one solution with \(1+\eta\) times a second
on sufficiently thin excisions, then send \(\eta\) to zero and interchange
the solutions. Periodicity permits comparison without an initial face,
by the maximum principle at a positive maximum of the difference.
Periodic convolution of ordered lifts, respecting their permutation,
approximates Lipschitz motions with the same speed bound and at least
half the separation. The estimates just proved pass to the limit.

\smallskip\noindent\emph{Two estimates independent of speed.}
At scale \(a\) use space scale \(a\), time scale \(a^2\) and
\(U=a^\alpha u\). In a rescaled cylinder \(B_1\times[-1,0]\)
inside the domain and free of trajectories one has \(U(0,0)\le C_q\).
Indeed a supersolution is
\[
 C\big((1-|y|^2)^{-\alpha}+(1+\tau)^{-\alpha/2}\big)
\]
for large \(C\), by \(\alpha q=\alpha+2\). One can first apply
comparison on slightly smaller cylinders.

Suppose the rescaled spatial \(B_4\) is interior and one path \(\zeta\)
remains in \(B_{1/2}\) for \(-2\le\tau\le-1\).
Then \(U(\cdot,0)\ge c>0\) on \(B_1\), uniformly in the motion.
Let \(\mathcal H\) be the zero initial and boundary heat potential on
\(B_4\) starting at \(-2\). Fix a nonzero nonnegative
\(\psi\in C_c^\infty(-2,-1)\) and put
\[
 P=\mathcal H(\psi\delta_{\zeta}),\qquad
 Z=\epsilon P-\epsilon^q\mathcal H(P^q).
\]
Positivity and compactness for the Dirichlet heat kernel bound the
first potential below on the final slice of \(B_1\). Gaussian domination
and Minkowski's inequality give
\[
 \sup_\tau\|P(\tau)\|_{L^q(B_4)}
    \le C\int_0^2 v^{-3(1-1/q)/2}\,dv<\infty .
\]
For the second potential on the final slice, the kernel is bounded
on the integration interval up to \(-1/2\), and \(P\) is bounded
after that time. Hence a single sufficiently small \(\epsilon\) works.
Away from the source \(Z_+^q\le\epsilon^q P^q\), giving lower
comparison wherever \(Z>0\). To justify the inner boundary comparison,
for this path alone use its Lipschitz constant \(M_\zeta\) and
\[
 |y-\zeta(\tau-v)|^2\ge\tfrac12|y-\zeta(\tau)|^2-M_\zeta^2v^2 .
\]
Integration gives \(P\le C_\zeta/|y-\zeta(\tau)|\). The prescribed
blow-up has \(\alpha>1\), so sufficiently thin excisions allow
comparison. The outer and initial values of \(Z\) are zero. Other
trajectories cause no difficulty since the positive part is bounded
away from the source. Only the excision radius can depend on the
speed in this argument.

\smallskip\noindent\emph{Continuity.}
Suppose motions converge uniformly to an admissible motion.
On compact subsets off the limiting paths the empty-cylinder estimate
and parabolic compactness give subsequential convergence to \(u_\infty\).
Near the wall one first bounds an inner interface by that estimate,
then uses the fixed Dirichlet data in the intervening collar.
For each small fixed \(a\), the limiting Lipschitz path moves by
\(O(a^2)\) over the preceding \(2a^2\) time interval. Eventually the
approximants stay within distance \(a/2\) of its endpoint there.
The occupied-cylinder bound thus makes \(V\) uniformly small in a
thin tube. At distance \(r\) from a limiting path, the estimates at
scales \(r/3\) and \(2r\) give
\(0<c\le r^\alpha u_\infty\le C\) for small \(r\).

Let \(M\) be the upper limit of \(r^\alpha u_\infty\) along a path as
\(r\downarrow0\), taking all times. If \(M>c_q\), rescale at a sequence
approaching this upper limit by its distances. The paths converge
locally to a stationary point in the rescaled variables. A punctured
compact limit of the solutions lies below \(M|y|^{-\alpha}\) and
touches it at unit distance and time zero. The latter function is a
strict supersolution there. The differential inequality at contact
is impossible. Reversing comparison at the positive lower limit rules
out a value below \(c_q\). Uniqueness now identifies every subsequential
limit, and the smallness of \(V\) on the tubes gives uniform convergence
on the full closed domain.

Conversely suppose \(V_j\to V\) uniformly. No new zeros can occur off
small tubes about the limiting paths. If some limiting point were
missed along a subsequence of times, pass to a limiting time and
separate the paths by disjoint fixed balls on a short interval about
it. No zero can cross the gaps. A whole ball would therefore be missed
on that interval. An empty cylinder then bounds \(V_j\) below at
the limiting zero, a contradiction. The number of points is fixed,
so matching is uniform. These sequential arguments apply with
convergent auxiliary parameters as well.

\smallskip\noindent\emph{Periods and relative data.}
First solve with the least positive integral pure time period in the
given lattice. Uniqueness identifies the translates on every other
seam, including oblique seams. This also proves parameter continuity
for the periodic problems. A chosen labelling lifts through a sphere
of degree at least two and through the filling and comparison cells.
The cells are contractible in the additional parameters and the
fixed boundary determines the transport in both physical periods.

Finally compact configuration data have a positive minimum separation
and wall margin. On \(B_0\) one may smooth the physical variables and
average with respect to the finite relabelling action. To retain given
data on the boundary of an auxiliary cell, retract a thin collar onto
that boundary in the auxiliary variables alone. Interpolate between
the boundary values and a sufficiently close smoothed approximation
in the collar. The two are uniformly close by continuity, so interpolation
preserves the separation. At each fixed parameter both motions are
Lipschitz in time. Proceed in increasing cell dimension, using the same
values on shared faces. The small homotopies thus obtained preserve
all relative classes. Applying the solution construction completes
the proof.
\end{proof}

\begin{lemma}[Reference section and deletion]\label{lem:template}
On \(B_0\) the reference section is homotopic to a constant ordered
configuration. On \(B_H\) it is homotopic to a section pulled back from a
circle. These statements hold for invariant subconfigurations as well.
On \(B\) the reference and its reflection in a vertical plane are in
the same component. In the lifted section spaces, forgetting \(*\)
admits a based section compatible with all pullbacks.
\end{lemma}
\begin{proof}
Ordered configuration spaces in dimension three are simply connected
by general position. Their second homotopy groups have one oriented
sphere for each unordered pair, detected by the direction of the pair.
This follows by successively forgetting one point, with fibre a ball
minus finitely many points and with a section \cite{FN}.
The only obstruction to a homotopy between two sections on a surface
is their difference in \(H^2\) with these coefficients. An odd order
stabilizer of a pair cannot swap it. One can thus orient each orbit
consistently and obtain a permutation lattice. Pullback to \(B_0\)
is the norm on coinvariants, which is injective for such a lattice.

Each direction map for \eqref{eq:beta} has the form \(Q_t v(s)\) on
\(B_0\). Its area integrand is a constant times \(\partial_s v_z\).
All degrees vanish, also after reflection. For \(H=\langle h\rangle\)
lift the coefficient of \(h\) in \(\rho|_{\Lambda_H}\) to an integral
linear form. Pull a path from a configuration to its \(h\)-translate
back by the resulting circle map. Its labelled degrees vanish as well.
The difference calculation proves the assertions.

If \(m_0\) is the greatest radius among the background points, place
the returning point at
\[
  \left(\tfrac52+\tfrac35\max(0,m_0-\tfrac32)\right)e_z .
\]
The radius lies strictly between \(m_0\) and \(4\), and is \(5/2\)
on the reference. This gives the section. The configuration fibration
is locally trivial by disjoint cutoff translations. The induced map
of continuous section spaces is a fibration, by homotopy lifting on
the base times the parameter cells. The section splits its homotopy
sequence. Proposition~\ref{prop:analytic} transfers the splitting to
the solution families, with a fresh solution after each change of points.
\end{proof}

\section{Sections, supports and the surface filtration}\label{sec:sections}
We now work with continuous configuration sections. All parameter
discs and homotopies in the proof will be brought back by
Proposition~\ref{prop:analytic}. We write \(R=\Z_{(p)}\). For a
\(G\)-module \(E\), let \(E_U\) and \(E^U\) denote coinvariants and
invariants. Put \(N_U=\sum_{g\in U}g\) and write \(N_h\) for
\(N_{\langle h\rangle}\). We use additive notation for vectors in \(G\)
and multiplicative notation for their operators on coefficients.
For a line \(H\) let
\begin{equation}\label{eq:transfers}
 T_H:E_G\longrightarrow E_H,\quad [z]\longmapsto
       \left[\sum_{g\in G/H}gz\right],\qquad
 j_H:E_H\longrightarrow E_G,\quad [z]\longmapsto[z] .
\end{equation}
The sum uses one representative of each coset. In particular
\(j_HT_H=p\). Define
\[
 \cT_U(E)=\ker(N_U:E_U\to E^U)=\tH^{-1}(U,E),\qquad
 \cK(E)=\bigcap_{H\in\cL}\ker(T_H:E_G\to E_H).
\]
Thus \(\cK(E)\subset\cT_G(E)\) and \(p\cK(E)=0\).
We use the standard Tate sequence, the restriction and transfer maps,
and Shapiro's lemma with the conventions of \cite{Brown}. In degree
\(-1\) restriction is \(T_H\), and corestriction is \(j_H\).

\subsection{Exact support and coherent deletion}
For a nonempty set \(A\) of labels let \(Z_A\) be the total homotopy
fibre of the cube of deletions based at the reference subconfigurations.
A point gives, for each \(I\subset A\), a map
\([0,1]^I\to X_{A\setminus I}\). At coordinate zero one deletes the
corresponding label in the map for the smaller subset \(I\).
At coordinate one the value is the reference. These conditions agree
on intersections. This model is an iterated homotopy fibre and varies
in a based bundle over any base preserving \(A\), by moving the reference
points in disjoint balls.

\begin{lemma}\label{lem:support}
The natural map \(\pi_j Z_A\to\pi_j X_A\) identifies its source with
\[
   (\pi_j X_A)^{\all}
       =\bigcap_{a\in A}\ker(\pi_j X_A\to\pi_j X_{A\setminus\{a\}}).
\]
The homotopy groups of ordered configurations split equivariantly into
summands indexed by exact subsets of labels, with the corresponding
full-support groups as coefficients.
\end{lemma}
\begin{proof}
To restore an omitted label, compress the retained configuration into
an inner ball and add the missing point outside. On homotopy groups
this is a section and commutes with deletion of the other labels.
Restoring multiple points in different orders gives homotopic maps
after further compression and an isotopy of the exterior points.
The spaces are simply connected, so the basepoint paths do not affect
the maps on homotopy groups. The resulting projections to retained
subsets multiply by intersection. Their commuting idempotents and
complements give the exact-support decomposition. At each stage of
forming the iterated fibre the next deletion is surjective on the
intersection of the previous kernels, by the same restoration.
The long exact sequences inductively give the asserted injection and
show that the fibres are connected and simply connected.
\end{proof}

On \(G\sqcup\{*\}\) the only \(G\)-invariant supports of size at least
two are \(G\) and \(G\sqcup\{*\}\). We call the latter the returning
summand. On it one can take \(*\) as the root fixed by every translation.
For the full background summand a fixed root is moved by translations.
The two actions will be computed separately.

\subsection{Cellular description}
Let \(E_j\) denote the \(j\)-th homotopy group of the fibre of a
configuration bundle or of the indicated total homotopy fibre.
Monodromy is relabelling, since the ordered configuration spaces are
simply connected. Use the left coefficient action determined by the
simultaneous quotient. Over the oriented two-torus \(B_U\), filter
\(\pi_k\Gamma\) of the section space by triviality over the vertex and
over the one-skeleton, denoting the respective groups by \(F^1,F^2\).
Then
\begin{equation}\label{eq:surface}
\begin{aligned}
 \pi_k\Gamma/F^1
      &=\ker(d_2:E_k^U\longrightarrow H^2(B_U;E_{k+1})),\\
 F^1/F^2&=H^1(B_U;E_{k+1}),\\
 F^2&=(E_{k+2})_U/d_2(E_{k+1}^U).
\end{aligned}
\end{equation}
Indeed the value at the vertex must be invariant. Having chosen paths
over the generating edges, the attaching loop gives its two-dimensional
obstruction \(d_2\). After contracting the vertex value, the edge values
must be a crossed homomorphism, with principal differences from changing
that contraction. After contracting the edges one obtains a sphere on
the oriented face. Changing the edge contractions adds a cellular
coboundary. Changing the vertex contraction compatibly with its edges
adds exactly the indicated \(d_2\). This also proves the formulas for an
arbitrary cell structure by subdivision. The top cohomology group is
the group of coinvariants. A physical disc representing the face lifts
to a sum of equally oriented discs, so pullback on that group is
\eqref{eq:transfers}. On crossed homomorphisms it is ordinary restriction.

On a proper cover both \(d_2\)'s vanish. By Lemma~\ref{lem:template}
the family of base configurations can be taken over a circle or a
point, where any invariant vertex value extends by a path. This works
for \(Z_A\) as well, since its construction follows the base configurations.
Over \(B\) the image of \(d_2\) is killed by \(p^2\), by pulling back to
\(B_0\) and projecting coinvariants back. It suffices to check its
vanishing at \(p\).

\begin{lemma}[Transfer of a vertex value]\label{lem:vertex}
For \(j\ge3\), a sum over the sheets of an invariant \(j\)-class
extending on a proper cover extends on \(B\). Consequently the
\(d_2\) from \(E_j^G\) vanishes on all proper-stabilizer supports.
\end{lemma}
\begin{proof}
Choose one little ball per sheet in a coordinate disc of the parameter
sphere \(S^j\), transporting their labels with the sheets. Their centres
can be chosen continuously since the ordered configuration of centres
in an open \(j\)-ball is simply connected for \(j\ge3\) and the base
has dimension two. Compactness permits positive continuous radii.
Pinch to the sphere for the corresponding sheet in each ball and use
the base section elsewhere. The vertex value is the required sum.
An invariant in an orbit of supports with stabilizer \(K<G\) is just
this sum from \(B_K\), where the vertex value extends. At \(j\ge4\)
the space of centres is also two-connected, so choices are homotopic
over the base. The resulting parameter transfer in that range commutes
with base change.
\end{proof}

\begin{lemma}[Reduction to invariant supports]\label{lem:reduction}
For an element of \(J_k\) the vertex is zero. Its edge class inflates
from \(H^1(G,E_{k+1})\) and restricts to zero in every
\(H^1(H,E_{k+1})\). If the edge class vanishes and the last denominator
in \eqref{eq:surface} is zero, its face belongs to \(\cK(E_{k+2})\).
Proper-stabilizer summands contribute to neither kernel.
\end{lemma}
\begin{proof}
Pullback to \(B_0\) kills the class. On \(p\Lambda\) principal differences
are zero, so the crossed homomorphism is zero there and factors through
\(G\). Inflation on each line is injective. The face assertion follows
from the top cellular description. For a support with stabilizer \(K\),
restrict to \(B_K\) and project to the chosen support. On cochains
this is the Shapiro identification for the induced orbit. This
restriction is available also for \(K=0\), by further pullback.
Equivalently in top degree the sum of translates followed by projection
picks the original representative in \(K\)-coinvariants. This proves
the detection assertion.
\end{proof}

For the degrees at issue, the edge kernel is \(p\)-primary by finite
group cohomology and the face kernel is killed by \(p\).
For the incoming face differential we always have \(j=k+1\ge3\).
These facts permit \(p\)-local computation without changing the
integral kernels. Indeed the two successive pieces just described
leave no prime-to-\(p\) part in the simultaneous kernel, and
localization is exact.

\section{The coefficient systems and change of root}\label{sec:roots}
\subsection{Rooted brackets}
Forgetting \(r\in A\) has fibre homotopy equivalent to
\(\bigvee_{i\ne r} S^2_i\), with deletion of \(i\) pinching the
corresponding sphere. The section gives an injection on fibre homotopy
groups. For full support the Hilton decomposition \cite{Hilton}
therefore starts at word length \(|A|-1\). A word of weight \(w\)
contributes a sphere \(S^{w+1}\). Use the loop adjunction and write
\([u,v]=uv-(-1)^{|u||v|}vu\) in the tensor algebra on degree-one letters.
This is the loop Hurewicz image of the Samelson bracket \cite{James}.

For \(|A|=n\) and \(w\le n+2p-4<2(n-1)\), every full multidegree has
a letter occurring just once. Fix one such terminal letter. The
right-nested brackets ending there span by graded Jacobi, moving the
subtree containing the terminal letter to the right at each step.
In the tensor expansion only the original word ends in this letter,
with coefficient one. This proves integral independence and supplies
a left inverse by coefficient extraction. The top-weight Hilton
generators are brackets, so these coordinates give the whole lattice
modulo shorter-weight torsion. We use the same argument with the
returning root, where the minimum length is \(n\).

Write \(t_{ij}\) for the two-sphere positive under
\((P_i-P_j)/|P_i-P_j|\). Then \(t_{ji}=-t_{ij}\). Two disjoint pairs
can move in disjoint balls, giving zero bracket. Moving a close pair
\(i,j\) internally and its centre relative to \(k\) gives a product
of two spheres and hence
\[
               [t_{ij},t_{ik}+t_{jk}]=0 .
\]
The factor coefficients follow by taking all pair degrees.
Putting \(x_i=t_{ir}\), one obtains
\begin{equation}\label{eq:der}
 [t_{ij},x_a]=D_{ij}x_a=
 \begin{cases}
 [x_i,x_j] & a=i,\\
 -[x_i,x_j] & a=j,\\
 0 & a\ne i,j .
 \end{cases}
\end{equation}
These are degree-one derivations. To translate a tree, translate both
ends of each edge, rewrite at the chosen reading root by
\eqref{eq:der}, and extract terminal coordinates. The process permits
a change in multiplicities at the reading root.

Let \(\cU(A)\) be the graded associative algebra over \(R\) on those
oriented edges with the displayed triple and disjoint-pair relations.
Its words split by the partition into components of their edge graph.
There is an integral normal form
\begin{equation}\label{eq:normal}
          T(x_i:i\ne r)\otimes\cU(A\setminus\{r\})
                       \xrightarrow{\ \cong\ }\cU(A)
\end{equation}
by multiplication. To see this, move root edges to the left by
\eqref{eq:der}. On the proposed normal form let \(x_i\) act by left
multiplication and the other edges act by
\(f\otimes a\mapsto D_{ij}f\otimes a+(-1)^{|f|}f\otimes t_{ij}a\).
The disjoint derivations supercommute. For the triple relation, the
value at \(x_i\) reduces to
\[
 [[x_i,x_j],x_k]+[[x_i,x_k],x_j]-[x_i,[x_j,x_k]]=0 .
\]
Interchange \(i,j\) for the second value, and the two terms cancel
at \(x_k\). The relations involving the root follow from
\eqref{eq:der}. Acting on \(1\otimes1\) recovers the proposed normal
tensor. Thus the full-support bracket part of this algebra is exactly
the above lattice of trees with its geometric action. A nonzero bracket
uses a connected graph, since separate components supercommute.

\subsection{The two lowest background weights}
Let \(L_\Z\) denote the multilinear Lie lattice on the \(n\) odd letters
\(x_i\), \(i\in G\). It is the bottom returning summand in
\(\pi_{n+1}X^+\). Write \(A=A_\Z\otimes R\), \(L=L_\Z\otimes R\), and
\(C_\Z=(\pi_{n+1}X)^{\all}\), \(C=C_\Z\otimes R\). For \(i\in G\)
write \(L_\Z(\widehat i)\) for the multilinear lattice omitting \(i\).
We will use the exact sequences
\begin{align}
 0&\longrightarrow A_\Z\xrightarrow{\iota}
     P^\circ_\Z=\bigoplus_i L_\Z(\widehat i)
      \xrightarrow{\partial}L_\Z\longrightarrow0,
     &\partial(q)&=\sum_i[x_i,q_i],                 \label{eq:trees}\\
 0&\longrightarrow C\xrightarrow{\Psi} R[G]\otimes\mathcal W
      \xrightarrow{\sum}\mathcal W\longrightarrow0.              \label{eq:cycles}
\end{align}
Here \(\mathcal W\) consists of coefficient lists on cyclic orders
of all \(n\) letters that change sign under reversal. The action on
each middle term is diagonal and the middle term is free over the group
ring, since its distinguished index is regular.

\begin{proof}[Proof of \eqref{eq:trees} and \eqref{eq:cycles}]
Use \(*\) as an auxiliary root, with \(x_i=t_{i*}\).
Each background bracket gives a derivation \(D\) with
\(Dx_i=[x_i,q_i]\) and \(\sum_i[x_i,q_i]=0\). Indeed the generators
have these properties, and if \(Ex_i=[x_i,v_i]\), with degrees
\(|D|=a\), \(|E|=b\), the tangential component for \([D,E]\) is
\begin{equation}\label{eq:tangent}
 [q_i,v_i]+(-1)^a Dv_i-(-1)^{ab+b}Eq_i .
\end{equation}
At weights \(n-1,n\) the \(q_i\) are unique. A word polynomial
supercommuting with \(x_i\) commutes with \(x_i^2\), hence is a
polynomial in \(x_i\), by comparing initial and terminal letters.
A pure one-letter bracket of length greater than two is zero in
the tensor algebra. Deleting any \(j\ne i\) now forces every word
of \(q_i\) to use \(j\). Also \(q_r|_{x_r=0}\) is the root tree
with \(t_{ri}\) replaced by \(x_i\). In \eqref{eq:tangent} the last
two terms vanish under this evaluation for a tree of root edges.
Using \(t_{ir}\) instead multiplies weight \(w\) by \((-1)^w\).

At weight \(n-1\) the \(q_i\) are multilinear on the other letters.
Projection to one of them gives an integral isomorphism from the
root lattice. The map \(\partial\) is onto by removing the first
letter of a right-nested bracket. Its kernel has rank \((n-2)!\).
The inclusion of the root lattice has saturated image, by projection
to any root, so \eqref{eq:trees} follows. In the tensor model
\(\sum x_i q_i\) is invariant under one cyclic step, since \(n-1\)
is even. This gives a second way of changing root at this weight.

At weight \(n\), take the torsion-free quotient first. The shorter
sphere contributes only two-torsion. Write \(R_i\) for removing a
terminal \(i\) and for zero on words with another ending. Let
\(\tr\) be the quotient by graded commutators. Define
\[
       \Psi_i(D)=\tr((R_i q_i)x_i),\qquad
       d(D)=\sum_i\Psi_i(D).
\]
In the top degree of interest the cyclic signs in this trace are
positive. To check the sum, decompose \(v_i\) by terminal letter.
Then
\[
 R_i(Dv_i)=D(R_i v_i)+(-1)^{a(b-1)}
          \sum_j(R_jv_i)x_jR_iq_j-(-1)^{ab}(R_iv_i)q_i .
\]
Substituting this and the interchanged formula in \eqref{eq:tangent}
gives \(d([D,E])=(-1)^aD d(E)-(-1)^{ab+b}E d(D)\).
In the double sums interchange \(i,j\) and cyclically exchange blocks
of lengths \(a,b\), giving the sign \((-1)^{ab}\) and cancellation.
The generators have zero divergence \(d\), proving the sum relation.

The tensor \(\sum x_iq_i\) now changes sign under a cyclic step.
Reversal of a Lie tensor on \(n\) odd letters has sign
\((-1)^{\binom n2+n-1}=1\), by induction on its bracket,
since \(p^2\equiv1\bmod 4\).
For a word \(u\) containing each letter except \(i\) once, the
coefficient of \(ui\) in \(q_i\) is the negative of that of \(iu\),
and hence the negative of that of the reversed \(u\) followed by \(i\).
This proves the reversal condition.

Finally omit the \(r\)-th output of \(\Psi\). If the others vanish
modulo \(p\), the terminal-letter basis forces the multilinear part
of every \(q_j\), \(j\ne r\), to vanish modulo \(p\).
Every tensor word with \(j\) repeated can be cycled to begin with
\(j\), leaving this multilinear part. Thus \(q_r|_{x_r=0}=0\)
modulo \(p\). The root coordinates give injectivity modulo \(p\).
Both ranks are \((n-1)(n-1)!/2\), so the map is an \(R\)-isomorphism
after omitting \(r\). The sum relation proves \eqref{eq:cycles}.
\end{proof}

An odd-order subgroup stabilizing an unoriented cyclic order acts
by rotations. Its stabilizer is either trivial or a line, and acts
trivially on the orientation. Hence \(\mathcal W\) is a sum of
permutation modules from proper subgroups. It follows that
\begin{equation}\label{eq:Ccohom}
 \tH^0(U,C)=0,\qquad H^1(U,C)\cong\tH^0(U,\mathcal W),\qquad
 \cT_U(C)\cong H_1(U,\mathcal W).
\end{equation}
The last two groups for \(U=G\) are detected by the lines, using
restriction to the stabilizer and projection.

\subsection{Stable range and the other weights}
Let \(M_t\) be the full-support bracket lattice in \(\cU(G)\) of
weight \(n+t\), so \(M_0=C\). The subscript \(t\) here is an integer
weight shift. The module without a numerical subscript,
\(M=A/pA\), will arise from a shorter sphere.

\begin{lemma}\label{lem:stable}
For \(1\le t\le2p-4\),
\begin{equation}\label{eq:stable}
 (\pi_{n+t+1}X)^{\all}_{(p)}
 \cong
 \begin{cases}
 M_t,&t<2p-4,\\
 M_t\oplus M\alpha_1,&t=2p-4 .
 \end{cases}
\end{equation}
Here \(\alpha_1:S^{n+2p-3}\to S^n\) represents a chosen integral
element of order \(p\) generating the \(p\)-primary group. The summands
in the last line have opposite signs under spatial reflection.
\end{lemma}
\begin{proof}
The largest difference between the homotopy degree and a contributing
sphere dimension is \(2p-3\le n-2\), within the Freudenthal range.
For clarity, in the mod \(p\) Adams calculation for the sphere the
lowest dual Steenrod generators are \(\tau_0,\xi_1,\tau_1\) in degrees
\(1,2p-2,2p-1\). No cobar word gives a positive stem below \(2p-3\).
In that stem a word must contain one \(\xi_1\) and otherwise
\(\tau_0\)'s. The two adjacent orders with \(\tau_0\) are boundaries,
using the reduced coproducts of \(\tau_1\) and \(\tau_0\xi_1\).
Only the filtration-one \(\xi_1\) survives. There is no incoming
differential or possible target. Convergence and finiteness of the
positive stable stems give one copy of \(F\), as in the stable theory
in \cite{Ravenel,RavBook}. At the endpoint, precomposition with this
stable element is additive and equivariant. The Hilton factors identify
its image with \(A/pA\). Reflection acts on a bracket of weight \(w\)
by \((-1)^w\) in the torsion-free quotient and on the short term by
\((-1)^{n-1}=1\). Since the top weight is odd at this endpoint, the
two eigenspaces separate over \(R\).
\end{proof}

We record the two module computations needed below. The proofs are
given in Appendices~\ref{app:lie} and \ref{app:weights}.
Let \(I_{RH}\) be the augmentation ideal of \(RH\). Write
\[
 \cY=\coprod_{H\in\cL}G/H,\qquad
 D_0=\ker(R[\cY]\xrightarrow{\sum}R).
\]
Form the incidence graph with vertices \(G\) and \(\cY\) and edges
joining each \(g\) to \(g+H\) for all \(H\). Let \(U_\Gamma\) be its
cycle lattice. Contracting the edges of one colour gives
\begin{equation}\label{eq:graph}
          0\longrightarrow U_\Gamma\longrightarrow(RG)^p
                            \longrightarrow D_0\longrightarrow0.
\end{equation}

\begin{proposition}\label{prop:lattices}
Set \(f=p^{p-2}(p-1)!-(p-1)\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item Up to a free summand the actual translation lattice \(L\) is
\[
         U_\Gamma^{\,p}\oplus
              \bigoplus_{H\in\cL}(\Ind_H^G I_{RH})^{\,f}.
\]
\item For \(1\le t\le2p-4\), \(M_t\) is a sum of free modules,
\(R[G/H]\) and \(\Ind_H^G I_{RH}\). Permutation summands with
nontrivial stabilizer can occur only at \(t=p-2,p-1\), and induced
augmentation summands only at \(t=p\) with \(p\ge5\).
In particular \(M_1\) has \(a_p\) copies of \(R[G/H]\) per line,
where \(a_3=9\) and \(a_p=0\) for \(p\ge5\).
\end{enumerate}
\end{proposition}

The full returning summand above its bottom weight has no short
\(p\)-primary sphere contribution through degree \(\kst+2\). With
root \(*\) fixed, each multidegree of weight \(n<w\le n+2p-4<2n\)
has a proper stabilizer. Indeed a translation-invariant multiplicity
function on all \(n\) letters would be constant. Here the multidegree
splitting is equivariant on orbits, since the root does not move.

\section{Transfer on the bottom lattices}\label{sec:bottom}
Define
\[
 K_p=\cK(L_\Z),\qquad \cK=\cK(M).
\]
In this section we construct an isomorphism \(\cK\to K_p\), including
its compatibility with both maps in \eqref{eq:transfers}. This
compatibility will be needed to interpret a difference of two spheres.

\subsection{The graph calculation}
The exact sequence \eqref{eq:graph} and
\(0\to D_0\to R[\cY]\to R\to0\) give
\begin{align}
 \tH^0(G,U_\Gamma)&=0,& H^2(G,U_\Gamma)&=F,\nonumber\\
 H^1(G,U_\Gamma)&=\{(a_H)\in F^{\cL}:\textstyle\sum a_H=0\},&
 H^1(H,U_\Gamma)&=I_{F[G/H]} .                       \label{eq:graphgroups}
\end{align}
Indeed the map in first homology from the page module to \(R\)
is the sum of line inclusions and is onto. The image of the ordinary
augmentation on invariants is \(pR\). In \(D_0\), invariant vectors
are constant on each colour with sum of their constants zero, and
the norm gives \(p\) times this lattice. On restriction to \(H\),
there are \(p\) fixed pages and the other pages are free \(H\)-orbits.
Splitting off the augmentation at one fixed page gives
\(D_0|_H\cong R^{p-1}\oplus (RH)^p\). Thus
\(\tH^0(H,U_\Gamma)=H^2(H,U_\Gamma)=0\).
First cohomology restricts by repeating the \(H\) coordinate on its
fixed pages. The formula on the right in \eqref{eq:graphgroups}
retains the transverse action of \(G/H\).

Dimension shifting in homology gives
\begin{equation}\label{eq:graphneg}
 0\longrightarrow\bigwedge\nolimits^2G
   \longrightarrow \cT_G(U_\Gamma)=H_1(G,D_0)
   \longrightarrow\ker\big(\textstyle\bigoplus_H H\to G\big)
   \longrightarrow0.
\end{equation}
Here \(H_2(H,R)=0\) and \(H_2(G,R)=\bigwedge^2G\) by the cyclic
resolution and K\"unneth formula. Restricting to \(H\) and including
in \(H_1(H,R[\cY])\) loses nothing on that line, since \(H_2(H,R)=0\).
The transfer to the line repeats its coordinate on the fixed pages,
with all other colours in free orbits. Consequently
\(\cK(U_\Gamma)=\bigwedge^2G\).

We give chain representatives to specify the exponent and orientation.
Fix the vertex \(o=0\). Pairs \((\lambda,g)\), with \(\lambda\) a graph
one-chain and \(\partial\lambda=go-o\), form an extension of \(G\)
by \(U_\Gamma\) under
\[
           (\lambda,g)(\mu,h)=(\lambda+g\mu,g+h).
\]
The associated cocycle is the double connecting class of the vertex
under the two graph sequences. It generates \(H^2(G,U_\Gamma)\)
because \(R[\cY]^G\to R\) has image \(pR\).
A path \(\ell\) from \(o\) to an \(H\)-fixed page gives
\(\gamma_h=(1-h)\ell\), hence an order-\(p\) lift for \(0\ne h\in H\).
For a basis \(h,v\), lifts \(A_1,A_2\) have commutator
\[
 Z=[A_1,A_2]=A_1A_2(A_2A_1)^{-1}
       =(1-v)\gamma_h+(h-1)\gamma_v .
\]
In particular \(N_h Z=N_v Z=0\).

The commutator construction works for any \(RG\)-lattice \(E\) with
\(E^G=N_GE\) and \(H^2(H,E)=0\) on all lines. The latter condition
allows order-\(p\) lifts. Their commutator defines natural maps, for
\(I=\langle h\rangle\), \(W=G/I\),
\begin{equation}\label{eq:comm}
 H^2(G,E)\longrightarrow\tH^{-1}(W,\cT_I(E))
                  \xrightarrow{\kappa_I}\cK(E).
\end{equation}
The first map takes \([Z]_I\) modulo the transverse differences.
Changing lifts adds only such differences or \(I\)-differences.
The second map sends a representative to \([Z]_G\). The transverse
norm condition kills its transfer to \(I\) and \(N_hZ=0\) kills all
other transfers. On passing to \(E_G\) the extension is central,
so the composite is alternating in the basis, with factor
\(\det(h,v)\) relative to the ordered periods. It is the face of the
inflated extension evaluated on that oriented square.

The composite is injective. If \(Z=(v-1)a+(h-1)b\), both \(N_ha\)
and \(N_vb\) are invariant, by the two norm identities. As they are
full norms, subtract suitable \(N_v u,N_hw\) from \(a,b\) to kill
these two norms without changing the expression. Replacing the
lifts by \(aA_1,(-b)A_2\) in additive kernel notation gives commuting
order-\(p\) lifts. This splits the extension. For the graph lattice
the three spaces in \eqref{eq:comm} have dimension one, by
\eqref{eq:graphgroups}--\eqref{eq:graphneg}. We orient the graph
generator by the ordered commutator.

In fact \(p\cT_G(U_\Gamma)=0\). For three nonzero vectors of distinct
directions with sum zero take the product of the three corresponding
path lifts. Its class in the coinvariants is killed by \(p\). In the
central quotient all commutators have exponent dividing \(p\) and
\(p\mid\binom p2\). The class is in the norm kernel since the lattice
is torsion free. Its image in the last term of \eqref{eq:graphneg}
is the three-vector relation up to a common sign. To check this
before contracting a colour, put \(D'=\ker(R[G]\oplus R[\cY]\to R)\).
Projection by contracting that colour splits off a free summand
from \(D'\), leaving \(D_0\). Let \(u_a\) be the three vectors,
\(g_a=\sum_{i\le a}u_i\), \(g_0=g_3=0\), and
\(\partial\ell_a=y_a-o\) for a page fixed by \(u_a\).
The product chain is
\[
        \sum_{a=1}^3 (1-u_a)g_{a-1}\ell_a .
\]
With bar differential \([u]\otimes z\mapsto (u-1)z\), its class
in \(H_1(G,D')\) is represented by
\(-\sum_a [u_a]\otimes g_{a-1}(y_a-o)\).
Indeed its differential telescopes, and lifting back to the edge
chains gives the displayed product. Project to the page module
and use Shapiro's lemma. Each fixed page contributes \(-u_a\)
in its own stabilizer. Use two fixed basis directions and each
other line in turn. Their relations form a basis of the last term,
while the commutator supplies the first. This proves the exponent
assertion.

\subsection{The integral kernel and its reduction}
On a summand \(\Ind_H^G I_{RH}\), Shapiro's lemma and the cyclic
resolution give zero in Tate degrees zero and two and one copy of
\(F\) in degrees one and minus one. Restricting to \(H\) gives the
transverse regular module in both odd degrees, and the other lines
see free modules. Applying Proposition~\ref{prop:lattices}(i) yields
\begin{equation}\label{eq:Lconcl}
 K_p\cong F^p,\quad p\cT_G(L)=0,\quad
 \tH^0(G,L)=\tH^0(H,L)=0,\quad
 \cT_H(L)\cong I_{F[G/H]}^{\,p}\oplus F[G/H]^{\,f}.
\end{equation}
Also \(H^1(G,L)\) is detected on the lines. The integral and localized
kernels coincide because \(j_HT_H=p\). For any independent \(h,v\)
and \(x\in K_p\) we have an integral representative
\begin{equation}\label{eq:Z}
     Z\in L_\Z,\qquad [Z]_G=x,\qquad N_hZ=N_vZ=0 .
\end{equation}
Use graph commutators, scaling by \(\det(h,v)^{-1}\) where necessary.
Clearing denominators prime to \(p\) and multiplying by a modular
inverse restores the class and keeps both norm equalities.

By \eqref{eq:trees}, \(H^1(U,A)=\tH^0(U,L)=0\) for \(U=G\) or a
line. We also have
\begin{equation}\label{eq:Aneg}
                     \cT_U(A)=H_1(U,L)=0 .
\end{equation}
For a line this follows from periodicity. For \(G\) the induced
summands reduce to \(H_2(H,R)=0\). A graph summand gives \(H_2(G,D_0)\),
the cokernel of \(\bigoplus_H H_3(H,R)\to H_3(G,R)\).
Dualize the finite groups into \(\Q/R\). By the universal coefficient
and K\"unneth formulas the dual restriction in degree four tests the
three monomials \(X_1^2,X_1X_2,X_2^2\) on the lines, where the \(X_i\)
are the two integral degree-two generators. The slopes \((1,0),(0,1)\)
and \((1,1)\) give injectivity. This proves \eqref{eq:Aneg}.

The coefficient sequence of multiplication by \(p\) on \(A\) and
\eqref{eq:trees} now give isomorphisms
\begin{equation}\label{eq:bock}
 \bock_U:\cT_U(M)\ \xrightarrow{\ \sim\ }\
       \tH^0(U,A)[p]\ \xrightarrow{\ \sim\ }\ \cT_U(L).
\end{equation}
In the second step use the exponent calculation in \eqref{eq:Lconcl}
and cyclic periodicity on lines. To evaluate, lift \(z\) to
\(\widetilde z\in A\), solve
\(N_U\zeta=\iota(N_U\widetilde z/p)\) in \(P^\circ=P^\circ_\Z\otimes R\),
and return \([\partial\zeta]_U\). The middle lattice is free, so the
norm equation has a solution. A change of lift adds a norm in \(A\),
and the ambiguity in \(\zeta\) is a sum of differences.
For \(j_H\) keep \(\zeta\) and apply a complementary norm to both
sides. For \(T_H\) replace \(\widetilde z,\zeta\) together by their
complementary norms. Thus \(\bock\) commutes with both arrows of
\eqref{eq:transfers}. In particular
\begin{equation}\label{eq:Km}
                     \bock_G:\cK\xrightarrow{\sim}K_p .
\end{equation}

For \(H=\langle h\rangle\) let \(W=G/H\), \(V_H=\cT_H(M)\), and
choose a complementary vector \(v\). Put \(Y=v-1\) on \(V_H\).
Equations \eqref{eq:Lconcl} and \eqref{eq:bock} give precisely blocks
of lengths \(p-1,p\). Since \(N_v=Y^{p-1}\) in \(FW\), we have
\begin{equation}\label{eq:twoiso}
 \begin{aligned}
 D_v=Y^{p-2}:\tH^{-1}(W,V_H)&\xrightarrow{\ \sim\ }\tH^0(W,V_H),\\
 \kappa_H:\tH^{-1}(W,V_H)&\xrightarrow{\ \sim\ }\cK,\qquad
                              [z]\longmapsto [z]_G .
 \end{aligned}
\end{equation}
The regular blocks give zero on both sides of the first line.
On an augmentation block the first basis vector goes to the last.
For the second line, \eqref{eq:Z} proves surjectivity for \(L\);
compatibility with \(j_H\) gives it for \(M\), and both dimensions
are \(p\). The maps are defined on the indicated Tate groups only.
In particular \(\bock_G\) is not by itself the operation that decodes
a difference of triangle boundaries.

\section{The first background obstruction}\label{sec:range}
\begin{proof}[Proof of Theorem~\ref{thm:range}]
First consider the incoming differential
\(d_2:E_{k+1}^G\to(E_{k+2})_G\) in \eqref{eq:surface}.
Lemma~\ref{lem:vertex} handles proper supports. For the invariant
ones use the bundles \(Z_A\) of Lemma~\ref{lem:support}.
Their maps to the corresponding configuration bundles preserve
the obstruction calculation. In the full space use the based section
of Lemma~\ref{lem:template} for the background and
\(Z_{G\sqcup\{*\}}\) for the returning term. The former splits the
deletion map on coefficients. Any discrepancy from restoring by
compression lies in its kernel, where the remaining terms are examined
separately.

At the first background degree \(n\), reflection gives \(+1\) on \(A\)
and \(-1\) on \(C\). The base homotopy of the reflected reference
back to \(\beta\) transports all deletion data. Naturality thus negates
the differential while fixing its source, so it vanishes at \(p\).
With \(C\) as source, all invariants are norms by
\eqref{eq:Ccohom}. The same holds for the first returning source
\(L\) by \eqref{eq:Lconcl}. Use Lemma~\ref{lem:vertex} from \(B_0\).
For later background sources apply Proposition~\ref{prop:lattices}(ii).
A generator of the invariants of \(R[G/H]\) is the sum over sheets
of a single \(H\)-fixed page. Induced augmentation modules have no
invariants. Free modules use full norms. The remaining returning
sources have proper multidegree stabilizer. Thus all these invariants
extend by transfer from proper covers. The exceptional short sphere
of \eqref{eq:stable} occurs at the last target only. The differential
therefore vanishes integrally, since its image is killed by \(p^2\).

In the edge layer \(H^1(G,A)=0\) by \eqref{eq:trees} and
\(\tH^0(G,L)=0\). The edge groups of \(C,L\) are detected by the lines
by \eqref{eq:Ccohom} and \eqref{eq:graphgroups}. The other sources
are free or induced from proper subgroups. Thus every element of
\(J_k\) has zero edge class by Lemma~\ref{lem:reduction}.
In the face layer \(A\) contributes zero by \eqref{eq:Aneg},
and \(C\) contributes zero by \eqref{eq:Ccohom}. All other bracket
terms are induced from proper subgroups except for the bottom
returning lattice \(L\), which occurs at \(k=n-1\) and contributes
\(K_p\). The only additional term is \(M\alpha_1\) at \(k=\kst\).
It contributes \(\cK\cong K_p\) by \eqref{eq:Km}.
All face components have now been considered. No prior background
filling is assumed.

Here are representatives and the actual cancellations on the covers.
At \(k=n-1\) use a face sphere with returning coefficient \(Z\) as in
\eqref{eq:Z}. The vanishing transfers mean precisely that each sum of
lifted spheres is a sum of relabelling differences. At \(k=\kst\)
choose \(\det(h,v)=1\), remove the first letter of each bracket of
\(Z\) to obtain \(\xi_0\in P^\circ_\Z\) with \(\partial\xi_0=Z\),
and set
\begin{equation}\label{eq:peel}
        b=N_h\xi_0,\qquad c=N_v\xi_0,\qquad z=N_G\xi_0 .
\end{equation}
All three belong to \(\iota A_\Z\). We suppress \(\iota\) on these
elements. Since \(N_G b=N_G c=pz\), \eqref{eq:bock} sends
\([b\bmod p]_G=[c\bmod p]_G=m\) to \(x=[Z]_G\).
In an oriented disc of \(B\), trivialize the reference and put
\begin{equation}\label{eq:sphere}
 S^{\kst}\wedge(D^2/\partial D^2)
       \xrightarrow{\ \alpha_1\ }S^n\xrightarrow{\ b\ }X .
\end{equation}
Use the reference elsewhere. This sphere can be taken in \(Z_G\),
giving coherent nullhomotopies on proper background deletions.
Over \(H=\langle h\rangle\) the face sum is
\[
       N_v b=N_h c=pc-(h-1)\sum_{a=0}^{p-1}a h^a c .
\]
On any other line take \(h\) as complement, obtaining \(N_h b=pb\).
The \(p\)-multiples vanish upon composition with \(\alpha_1\).
A difference \((h-1)y\) cancels by carrying a local sphere along
the physical loop of residue \(-h\) and cancelling opposite spheres
in one disc. This also implements the returning cancellations.

In the relative approximation of Proposition~\ref{prop:analytic},
cut off the change of motion inside a slightly larger concentric disc.
On the intervening annulus the original motion is the reference, so
interpolation with a uniformly close approximation preserves separation.
Restore the returning point by Lemma~\ref{lem:template} and solve again
over the entire time period. The forgetful map is split and its kernel on the
simultaneous kernel in degree \(\kst\) is zero by the returning
calculation. This proves the isomorphism and the asserted support of the change in motion.
A nonzero \(m\) cannot bound on \(B\), even allowing all the points to
move. For a prescribed boundary in the same class, attach its based
homotopy to the representative as an outer shell of the filling.
The same shell on every face transports comparisons as well.
Proposition~\ref{prop:analytic} finishes the return to solutions.
\end{proof}

\begin{remark}\label{rem:scope}
Full support in \eqref{eq:sphere} concerns the \(n\) background
labels. For a nonzero class its lift to the full family survives
deletion of \(*\). The inference from background to full-family
fillability in degree \(\kst\) requires membership in the simultaneous
kernel. In other degrees a projected face calculation can decide an
extension problem only after the edge class and every other possible
face component have been accounted for. In a two-branch test this
requires using the same pair of branches for all possible face components.
\end{remark}

\section{From relative discs to period extensions}\label{sec:discs}
From here through Section~\ref{sec:profiles} put \(k=\kst\).
We use paths in the order travelled, from left to right, and the
commutator \(AB(BA)^{-1}\). For the simultaneous quotient of
Section~\ref{sec:main}, positive physical transport changes a fibre
coordinate by the inverse relabelling. Conjugation by a lifted path
with the stated product of paths is the inverse of that transport.
It gives the left action used on all our modules.

\subsection{A single comparison}
At each physical point \(b\) take the space of extensions of the given
sphere in the ordered configuration fibre. These form a fibration
\(\mathscr P\to B\) obtained by pulling the restriction fibration
from discs to their boundaries back along the family. If a fibre is
nonempty, its components form a torsor for \(\pi_{k+1}\) of the
configuration space. In each component its fundamental group is
\(E'=\pi_{k+2}\) of that space. Indeed a reference disc supplies a
homotopy of the boundary to a constant, and adding the corresponding
shell identifies the fibre up to homotopy with a \((k+1)\)-fold loop
space. Changing base paths inside a component does not change the
abelian kernel.

\begin{lemma}\label{lem:oneedge}
Two fillings on distinct line covers, joined by a relative comparison
on \(B_0\), imply the existence of a filling on every line cover.
This holds with all the integral coefficients retained.
\end{lemma}
\begin{proof}
At the zero pages the comparison puts both discs in one component
\(c\). It is preserved by the two period sublattices, which generate
\(\Lambda\). In the corresponding fibration of components,
asphericity of \(B\) gives
\begin{equation}\label{eq:integerext}
      1\longrightarrow E'\longrightarrow E_c=\pi_1\mathscr P_c
                     \longrightarrow\Lambda\longrightarrow1 .
\end{equation}
Transport the two base discs to a common basepoint by fibre paths.
Their sections split this extension over the two sublattices.
The comparison on \(B_0\) conjugates the splittings on \(p\Lambda\)
by an element of \(E'\). As \(p\Lambda\) acts trivially on \(E'\),
they agree there. The common image commutes with the kernel and both
sublattice images, hence is central. Quotient by it to get an extension
\(E''\to G\) with the original kernel \(E'\). The map taking the period
and the quotient identifies
\(E_c\cong\Lambda\times_G E''\).

For any \(H=\langle h\rangle\), lift the scalar of \(h\) on \(\Lambda_H\)
to an integral linear form \(\ell\) and take any lift \(\widetilde h\)
of \(h\) in \(E''\). A splitting over \(\Lambda_H\) is
\[
          \lambda\longmapsto
             (\lambda,\widetilde h^{\,\ell(\lambda)}) .
\]
No order condition is imposed on \(\widetilde h\).
Realize it by paths on the edges of the torus \(B_H\).
The boundary word of the face is trivial in the total fundamental
group. Fill it, and correct the projection relative to the boundary
by lifting a homotopy, using \(\pi_2 B=0\). This gives a section over
the surface and hence an actual filling. These new fillings need
not share the original splitting on \(p\Lambda\).
\end{proof}

\subsection{A connected set of comparisons}
For the necessary conditions on the full family, first forget the
returning point and solve again. Lemma~\ref{lem:oneedge} has already
put the input in the domain of Theorem~\ref{thm:range}, where this
operation preserves the class. Work with \(X\). The obstruction
of \eqref{eq:integerext} on the oriented square is exactly the
surface face class. Indeed one chooses paths over the two generating
edges and takes the boundary of the square. Changing the invariant
component \(c\) adds an image of the last \(d_2\) in \eqref{eq:surface},
which was proved zero. Project \(E'=\pi_{k+2}X\) by localization,
full support and \eqref{eq:stable} onto \(M\). The resulting
extension over \(\Lambda\) has class \(m\in\cK\) determined by the
boundary family.

Suppose comparisons join a connected set of at least two directions.
The common image of \(p\Lambda\) in the preceding proof propagates
along paths in this graph. Quotient by that image and push the
kernel out to \(M\). The result is a finite extension
\begin{equation}\label{eq:finite}
      1\longrightarrow M\longrightarrow\widetilde G
                 \longrightarrow G\longrightarrow1
\end{equation}
split on every vertex line of this component. Its pullback recovers
the projected extension over \(\Lambda\). Different components may use
different common images. In the quotient of \eqref{eq:finite} with
central kernel \(M_G\), arbitrary lifts of \(P,Q\) satisfy
\begin{equation}\label{eq:central}
              [[A_1,A_2]]_G=\det(P,Q)\,m.
\end{equation}
This follows from alternation and bilinearity of the central
commutator, with sign fixed by the ordered physical periods.

\subsection{The geometry of the triple product}
Write \(b_a=\det(h_a,g)\) for the page \(g+H_a\).
Use \(c_i,c_j,c_l\) from Theorem~\ref{thm:recover} and set
\(d=c_ic_jc_l\). The branch number is
\begin{equation}\label{eq:number}
               r=(c_i b_i+c_j b_j+c_l b_l)/d\in F .
\end{equation}
Indeed \(\sum_a c_a h_a=0\). Simultaneous sheet translations give
the two-dimensional kernel of the numerator, and any two pages
determine the third on a fixed branch. The unique common representative
of pages \(i,j\) is
\[
          g_{ij}=(b_i h_j-b_j h_i)/\det(h_i,h_j).
\]
The displacement at vertex \(i\) is \(g_{ij}-g_{li}=-r c_i h_i\).
To check its sign, let \(a_i(\lambda)\) be the path in the disc
bundle following the zero-page disc along the lattice path \(\lambda\).
The square swept out by the comparison gives the identity of paths
up to relative homotopy
\[
 p_{ij}(g)\simeq a_i(-\widetilde g)^{-1}
                    p_{ij}(0)a_j(-\widetilde g).
\]
The adjacent segments at vertex \(i\) therefore combine to
\(-\widetilde g_{li}+\widetilde g_{ij}\). Modulo the common period
image the three successive steps are \(rP,rQ,rS\), where
\begin{equation}\label{eq:steps}
        P=-c_i h_i,\qquad Q=-c_j h_j,\qquad S=-c_l h_l,
        \qquad P+Q+S=0,\qquad \det(P,Q)=d .
\end{equation}

\subsection{The boundary sphere}
At one physical point and one triple of pages, put the three
comparisons on the three sides and keep the original family on the
remaining boundary. This is a map
\[
                \partial(D^{k+1}\times\Delta^2)\longrightarrow X .
\]
Orient the loop of discs by \(ij,jl,li\), with the loop parameter
before the disc coordinates. The shell identification gives its
adjoint sphere. The face convention agrees with the ordered period
square, since interchanging parameter blocks of sizes \(2,k\) has
positive sign. Project the sphere to \(M\) and pass to coinvariants,
obtaining \(\ol R(r)\in M_G\). Moving within a branch or changing
the triple simultaneously only changes labels. A triangle interior
forces this class to vanish.

Let \(A_1,A_2,A_3\) be the order-\(p\) lifts from the three splittings
of \eqref{eq:finite}, for \(P,Q,S\), respectively. Set
\(Z'=[A_1,A_2]\), \(D'=A_1A_2A_3\), both in \(M\).
After centralizing the kernel, the paths of the zero-page comparisons
and the basepoint paths contribute a common constant \(a\).
The remaining product is \(A_1^r A_2^r A_3^r\).
The commutators for pairs \(12,13,23\) in \eqref{eq:central} have
coefficients \(d,-d,d\). Collecting powers gives
\begin{equation}\label{eq:polynomial}
       \ol R(r)=a+r[D']_G+\binom r2 d m,\qquad
                          \binom r2=\frac{r(r-1)}2\in F .
\end{equation}
The cancellation of \(a\) across branches requires a shared triple
of comparisons.

\section{Recovering the class from two boundary spheres}\label{sec:recover}
Define a map on the full norm kernel, for \(H=\langle h\rangle\)
and a complementary vector \(v\), by
\begin{equation}\label{eq:Theta}
 \Theta_H(y)=-\frac{1}{\det(h,v)}
       \bock_G\kappa_H D_v^{-1}\,\overline{T_H y}
              \quad\in K_p,\qquad y\in\cT_G(M).
\end{equation}
The bar on \(T_H y\) denotes its class in
\(V_H^{G/H}/N_vV_H\). The transfer is invariant under the quotient
and \(N_H T_H y=N_Gy=0\), so this operation is defined.
If \(v'\equiv\lambda v\pmod H\), expansion of
\((v'-1)^{p-2}\) on the quotient gives \(\lambda^{p-2}D_v\).
Higher powers are norm multiples. The factor \(\lambda^{-1}\)
cancels the change of determinant after inversion. Thus the
definition depends on the chosen \(h\) but is independent of \(v\).

\begin{proof}[Proof of Theorem~\ref{thm:recover}]
Use \eqref{eq:steps} and the lifts in \eqref{eq:polynomial}.
Commuting \(A_1^p,A_2^p\) with the other element gives
\(N_PZ'=N_QZ'=0\). Before centralization there is an identity in
the actual kernel \(M\),
\begin{equation}\label{eq:power}
 N_{P+Q}D'=(A_1A_2)^p
      =-\sum_{a=0}^{p-1}P^a\sum_{b=0}^{a-1}Q^b Z' .
\end{equation}
Indeed \(A_1A_2=D'A_3^{-1}\), and in collecting the next pair
after \(A_1^aA_2^a\) one moves the new \(A_1\) past \(A_2^a\).
This gives precisely the \(a\)-th row with its minus sign.
Applying \(N_P\) yields \(N_GD'=0\). Reduce modulo \(P-1\).
The coefficient of \(Q^b\) on the right is \(-(p-1-b)\). Since
\[
 (Q-1)^{p-2}=-\sum_{b=0}^{p-1}(b+1)Q^b\quad\text{in }F[G/H_i],
\]
we obtain
\begin{equation}\label{eq:internal}
            T_{H_i}[D']_G=-D_Q[Z']_{H_i}\quad\text{in }V_{H_i} .
\end{equation}
Here the right side uses the operator before passing to its Tate
quotient. By \eqref{eq:central}, \(\bock_G[Z']_G=dx\).
As \(d=-c_i\det(h_i,Q)\), \eqref{eq:Theta} applied to \eqref{eq:internal}
gives \(-c_i x\). The quadratic term in \eqref{eq:polynomial} has
zero transfer since \(m\in\cK\). Subtract the two polynomials and
cyclically permute the three vertices. This gives
\begin{equation}\label{eq:difference}
 \Theta_{H_a}(\ol R(t_0)-\ol R(s_0))=-(t_0-s_0)c_a x,
                      \qquad a=i,j,l .
\end{equation}
The difference is in \(\cT_G(M)\) by the norm calculation.

For later use let \(H\) be external to the triple. Use ordinary group
transfer from \(\widetilde G\) to the abelianization of the inverse
image of \(H\). In that subgroup the kernel maps to \(M_H\), since
a single lift of the cyclic generator together with \(M\) generates
it and its commutator subgroup is \((h-1)M\).
Each \(A_j\) permutes the cosets in one \(p\)-cycle and contributes
its \(p\)-th power, which is trivial. On \(M\) the transfer is
\eqref{eq:transfers}. Hence \(T_H[D']_G=0\) and the entire difference
has zero external transfer.
\end{proof}

If the same comparisons bound twice, the two projected classes are
both zero. The theorem forces \(x=0\) and Theorem~\ref{thm:range}
gives an original filling. Conversely its pullback with constant
comparisons works on every branch. This proves the two-branch assertion
for the prescribed boundary, including the case with a returning point.
The proof of sharpness requires realizing comparison data for every
nonzero \(x\).

\section{Realization over graphs of comparisons}\label{sec:real}
Let \(\mathcal G\) be a connected graph on a subset \(S_0\subset\cL\)
with at least two vertices. Let \(K\) have a vertex for each page of
each chosen colour and all pairs of pages over every edge of
\(\mathcal G\). Then
\[
        T=B_0\times_G K\xrightarrow{\ \pi\ }B
\]
uses the simultaneous action. It is the union of the vertex spaces
\(B_H\) and a cylinder \(B_0\times[0,1]\) for each edge, attached by
the covering projections. A configuration filling over \(T\) means
precisely a vertex filling for each colour and a relative comparison
on each edge. The total dimension is three. Adding triangle orbits
increases the dimension bound to four.

\begin{lemma}[Realization with fixed projected data]\label{lem:real}
For a given input in the simultaneous kernel with projected face
\(m\in\cK\), an extension class \(e\in H^2(G,M)\) is obtained on
\(\mathcal G\) by the construction of \eqref{eq:finite} if and only if
\begin{equation}\label{eq:exists}
       \rho^* e=m\in H^2(\Lambda,M)=M_G,\qquad
                      e|_H=0\quad(H\in S_0).
\end{equation}
For a representative extension satisfying \eqref{eq:exists}, the
homomorphic splittings on the vertex lines may be prescribed.
After basepoint paths are fixed along a spanning tree, each remaining
edge may also be given an arbitrary kernel value in \(M\).
\end{lemma}
\begin{proof}
Necessity was proved in Section~\ref{sec:discs}. For sufficiency we
construct a section with the stated fundamental group data and remove
its three-dimensional obstruction.

\smallskip\noindent\emph{A Moore space.}
Write \(Z_b\) for the fibre of the background bundle \(Z_G\).
It is \((n-1)\)-connected, with \(\pi_n=A_\Z\) torsion free and
\(\pi_{n+1}=C_\Z\), by the full-support calculation.
Take the based cofibre sequence
\[
 S^{n-3}\xrightarrow{p}S^{n-3}\longrightarrow W_0
                       \xrightarrow{q_0}S^{n-2}
\]
and the bundle with fibres \(Y_b=\Map_*(W_0,Z_b)\).
In positive degrees the sequence gives
\[
 0\longrightarrow \pi_{n-2+j}Z_b/p
  \longrightarrow\pi_jY_b\longrightarrow
                (\pi_{n-3+j} Z_b)[p]\longrightarrow0 .
\]
Thus \(Y_b\) is simply connected and
\begin{equation}\label{eq:Y}
               \pi_2Y_b=M,\qquad \pi_3Y_b=C_\Z/p .
\end{equation}
Reflection acts by \(+1,-1\), respectively. The shorter contribution
to \(C_\Z\) is two-torsion.

Let \(\alpha^-:S^k\to S^{n-2}\) be the double desuspension of
\(\alpha_1\). Stable exactness of the cofibre sequence and
\(p\alpha^-=0\) give a stable lift to \(W_0\).
Since \(W_0\) is \((n-4)\)-connected and
\(k=n+2p-5\le2(n-4)\), Freudenthal's theorem
\cite[Corollary~4.24]{Hatcher} gives an actual map
\(f_0:S^k\to W_0\) with \(q_0f_0\simeq\alpha^-\).
At \(p=3\) equality is in the isomorphism range. This argument uses
exactness after stabilization before returning to spaces.

\smallskip\noindent\emph{A path fibration and reflection.}
In a small disc in the open face of \(B\) represent \(m\) by a tree
\(b_*\in A_\Z\). Use local trivialization and
\[
 W_0\wedge S^2\xrightarrow{q_0\wedge1} S^n
                               \xrightarrow{b_*} Z_b
\]
there and the base section elsewhere, giving a section \(\sigma\)
of \(Y\). Let \(\mathscr D\) consist fibrewise of paths from the
constant map to \(\sigma\). Its fibre is connected, with fundamental
group \(M\) and second homotopy group \(C_\Z/p\). The fundamental
group of the total space is the period extension of class \(m\).
In fact the canonical lifts on the one-skeleton are the constant
paths, and the positively oriented boundary of the disc, contracted
inwards, evaluates to \(b_*\bmod p\) under \eqref{eq:Y}.
Angle followed by inward radius gives the positive orientation.

Reflect the spatial ball and use Lemma~\ref{lem:template} to transport
the base family back, simultaneously on all deletions. The resulting
based map \(J\) on \(Y\) sends \(\sigma\) to a section homotopic to
\(\sigma\) relative to the outside of the small disc. Indeed the
family of based maps on a trivialized disc can be contracted to its
value at one point, and the action on \(\pi_2Y_b\) is positive.
Apply \(J\) to paths and append that homotopy. This self-map of
\(\mathscr D\) fixes \(M\) and the chosen lifts of both generators
on the one-skeleton, so it fixes all of \(\pi_1\mathscr D\).
Its action on the second homotopy group of the fibre is negative.

\smallskip\noindent\emph{Keeping the integer periods.}
By extension classification, \eqref{eq:exists} gives an isomorphism
\[
           \pi_1\mathscr D\cong\Lambda\times_G\widetilde G
\]
inducing the identity on the kernel and quotient. Choose the specified
splittings \(\sigma_H:H\to\widetilde G\). The cylinder description
and van Kampen give generators for \(\pi_1T\) consisting of the
vertex groups \(\Lambda_H\) and one letter per edge off a spanning
tree. Tree edges identify the two copies of \(p\Lambda\). The other
letters conjugate the corresponding copies into each other.
Map a vertex element to \((\lambda,\sigma_H(\rho\lambda))\) and an
off-tree letter to \((0,w_e)\) with \(w_e\in M\) arbitrary.
The relations hold because the common image is the central subgroup
\((p\Lambda,1)\). This defines a lift
\(\varphi:\pi_1T\to\pi_1\mathscr D\) of \(\pi_*\).

Choose paths on a tree of the one-skeleton, realize the other
generators by the designated lifts, and fill the two-cells using
their relations. As in Lemma~\ref{lem:oneedge}, \(\pi_2B=0\) and
relative homotopy lifting correct the projections. This gives a
section over \(T^{(2)}\).

\smallskip\noindent\emph{Three-cells.}
The fibre is equivalent to a connected loop space, hence simple.
The sphere on each attaching boundary gives an obstruction class
\[
                o(\varphi)\in H^3(T;\mathcal C),
           \qquad \mathcal C_b=C_\Z/p
\]
with the relabelling local system. Changing the fillings of the
two-cells adds a cellular coboundary. Two choices on the one-skeleton
giving the same based \(\varphi\) can first be homotoped on a tree
and then on each remaining edge over the base. For the last step
the edge difference is zero in the total space and the fibre
fundamental group injects because \(\pi_2 B=0\). This shows precisely
why the obstruction class depends only on the specified lift.
The path self-map fixes that lift and negates every obstruction sphere.
Hence \(o(\varphi)=-o(\varphi)\). The coefficients are killed by the
odd prime \(p\), so the class is zero. Adjust the two-cells and fill
the three-cells. This use of reflection requires neither a strict
involution on paths nor an extension over any four-cell.

\smallskip\noindent\emph{Returning to the boundary family.}
Precompose the paths by \(f_0\), project from \(Z_b\) to \(X\), and
use the path parameter as cone radius. The boundary sphere on the
physical disc is \(b_*\Sigma^2(q_0 f_0)=b_*\alpha_1\) up to based
homotopy. The induced map on kernels followed by projection is
\(M\to\pi_{k+2}X\to M\), the identity by \eqref{eq:Y} and the same
orientation. Fixing the cone centre and the basepoint radius causes
no further restriction. The restriction to that radius has contractible
target, a path space with just its outer endpoint fixed, and is a
fibration. Consequently the pushed-out extension map fixes kernel and
quotient and is an isomorphism. It preserves the indicated common
period image, vertex splittings and edge values.
Use the returning section if needed. Theorem~\ref{thm:range}
identifies the resulting class with the given input. Adding the same
outer shell on all faces, followed by relative approximation and
solution of the equation, keeps the entire original boundary.
Only projected data were prescribed in this construction.
\end{proof}

\section{Graphs, one branch and two branches}\label{sec:graphs}

\subsection{Omitting one direction}
\begin{lemma}\label{lem:missing}
For any \(H=\langle h\rangle\) and \(m\in\cK\), there is an extension
\eqref{eq:finite} inflating to \(m\) and split over every line other
than \(H\).
\end{lemma}
\begin{proof}
Take a complementary \(v\), put \(d_0=\det(h,v)\), and use
\eqref{eq:Z} with \([Z]_G=d_0 x\), \(x=\bock_G(m)\).
Lift to \(\xi_0\) with \(\partial\xi_0=Z\), and put
\(T'_v=\sum_{a=0}^{p-1}a v^a\). In \(L_F=L/pL\) the assignments
\[
                   a(h)=T'_vZ,\qquad a(v)=0
\]
define a crossed homomorphism. The two power relations follow from
the norms and \((v-1)T'_v=p-N_v\) gives the commutation relation.
Use the group
\begin{equation}\label{eq:omission}
 E(a)=\{(u,g)\in(P^\circ/pP^\circ)\rtimes G:\partial u=a(g)\}.
\end{equation}
Its kernel is \(M\). For lifts \(u_h=T'_v\xi_0,\ u_v=0\) the commutator
is \((1-v)u_h+(h-1)u_v=N_v\xi_0-p\xi_0\).
Modulo \(p\) it is represented by the integral tree \(c=N_v\xi_0\).
Since \(N_G c=pN_G\xi_0\), the value under \(\bock_G\) is
\([Z]_G=d_0x\). Dividing by the determinant gives inflation \(m\).

We verify splitting also on the oblique lines. The \(v\) direction
is split already. There is an integral extension by \(L_\Z\)
with order-\(p\) lifts \(A_1,A_2\) of \(h,v\) having commutator \(Z\).
In the rational semidirect product take
\((0,h),(T'_h Z/p,v)\) and generate with \(L_\Z\).
The norm and commutator equations verify the presentation, since
collecting any word with trivial image in \(G\) leaves an integral
kernel element. Every \(\ell=h+sv\), \(1\le s<p\), has an order-\(p\)
lift \(C_\ell\) there, because \(H^2(\langle\ell\rangle,L_\Z)=0\)
by \eqref{eq:Lconcl} and annihilation by \(p\).
Put \(Q=v^s,\ U_s=\sum_{j=0}^{s-1}v^j,\ D_s=A_1A_2^s C_\ell^{-1}\).
Use multiplicative notation for \(\ell=hQ\) in the group ring.
The collection in \eqref{eq:power}, with \(A_2^s\) as second lift,
gives
\[
 F_s(T)=-\sum_{a=0}^{p-1}T^aQ^{-a}\sum_{b=0}^{a-1}Q^b,\qquad
                  N_\ell D_s=F_s(\ell)U_s Z .
\]
Modulo \(p\), \(F_s(1)=\sum_{j=1}^{p-1}jQ^{-j}=-s^{-1}T'_v\).
Also \(T'_v U_s Z=sT'_v Z\bmod p\) by the \(v\)-norm condition.
Take the polynomial difference quotient before substitution and form
\[
 t_s=\left.\frac{F_s(T)-F_s(1)}{T-1}\right|_{T=\ell} U_s Z
                                      -(\ell-1)^{p-2}D_s .
\]
Multiplication by \(\ell-1\) gives \(N_\ell D_s+T'_vZ-N_\ell D_s\)
modulo \(p\). Thus \((\ell-1)t_s=a(\ell)\).
For any \(\partial\widetilde t_s=t_s\bmod p\),
\(((\ell-1)\widetilde t_s,\ell)\) is an order-\(p\) lift in
\eqref{eq:omission}. This proves all the required splittings.
\end{proof}

\subsection{The connected case}
There is an isomorphism
\begin{equation}\label{eq:modres}
 H^2(G,M)\cong H^1(G,L_F)
       \xrightarrow{\ \mathrm{res}\ }
       \bigoplus_{H\in\cL}H^1(H,L_F)^{G/H}.
\end{equation}
For the first arrow reduce \eqref{eq:trees} modulo \(p\) and shift
through the free middle term. For the second apply the graph
decomposition. In a graph summand \(H^1(G,U_\Gamma/p)\) is
\(\tH^0(G,D_0/p)\). The invariant vectors are constant on each
colour and automatically have total sum zero since every colour has
\(p\) pages. The full norm vanishes. On \(H\) the fixed pages give
\(I_{F[G/H]}\), whose transverse invariants are the constant line.
Restriction reads precisely one coordinate per colour. An induced
augmentation summand contributes one constant line on its own colour
by Shapiro's lemma, and a free summand contributes nothing.
This proves \eqref{eq:modres}. The distinction from the integral
sum-zero condition of \eqref{eq:graphgroups} is essential.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:comparison}]
For a connected graph on all directions, the common extension
restricts to zero on every line. By \eqref{eq:modres} it vanishes,
so \(m=0\). A disconnected graph has each component contained in a
proper set of directions. Apply Lemmas~\ref{lem:missing}
and \ref{lem:real} separately to each component containing an edge.
An isolated vertex uses its given existence of a filling. Conversely
a filling over the original base supplies all comparisons. The
edge count is the minimum size of a connected graph on \(p+1\) vertices.

Two or three prescribed directions always omit at least one line.
Thus all classes of \(J_k\) admit comparisons on a tree joining
those directions. For a triple fix comparisons \(ij,il\) and a
branch \(s_0\). Projection of the branch to the \(jl\) product is
an isomorphism. Use its inverse to define the \(jl\) comparison by
following \(ji\) and then \(il\). The triangle retracts onto the
two chosen edges, giving a continuous interior relative to the
prescribed boundary. Its third edge is unique up to homotopy
relative to endpoints and the original sphere, by the path
composition criterion for a filling. If \(x\ne0\), different branches
force different third-edge classes, since otherwise the same three
comparisons would bound twice, contrary to \eqref{eq:difference}.
This proves the single-branch statement and, with
Lemma~\ref{lem:oneedge}, all remaining rows of the table.
\end{proof}

\begin{corollary}\label{cor:extent}
For a connected graph meeting at least two directions and omitting
\(r\ge1\) directions, a fixed \(x\) is represented by exactly
\[
                         p^{\,r(p+f)-p}
\]
extension classes with fixed kernel and quotient. This counts neither
the splittings nor the continuous maps.
\end{corollary}
\begin{proof}
Each line in \eqref{eq:modres} contributes \(p+f\) dimensions, and
every inflation belongs to \(\cK\), since the map on each
\(\Lambda_H\) factors through \(\Z\). By Lemma~\ref{lem:missing}
the inflation map from the \(r\) remaining summands is onto \(\cK\).
Apply \eqref{eq:Km} and Lemma~\ref{lem:real}.
\end{proof}

\subsection{The cohomological test and the actual test}
Let \(T_e,T_s,T_{s,t}\) be the bases obtained by using one comparison
edge, a triangle on one branch, and that triangle on two distinct
branches. Here \(s,t\in F\) label branches. In the last two cases
attach the indicated orbits of triangles to the complex of pages.
If \(\Gamma_T\) denotes the corresponding space of configuration
sections, the kernels of pullback are
\begin{equation}\label{eq:tablekern}
\begin{array}{c|ccc}
 \text{source}&T_e&T_s&T_{s,t}\\ \hline
 \pi_k\cP\ \text{or}\ \pi_k\cQ\ \longrightarrow\ \pi_k\Gamma_T
                                      &F^p&F^p&0\\
 H^2(B;M)\ \longrightarrow\ H^2(T;M) &\cK&\cK&0 .
\end{array}
\end{equation}
The first row is the theorem by the cylinder and triangle descriptions.
For the second row the five-term sequence of the universal cover gives
an injection \(H^2(\pi_1T;M)\to H^2(T;M)\), since the cover is simply
connected. Vanishing is therefore equivalent to lifting \(\pi_1T\)
to the period extension of the class. On an edge, take the common
period quotient and use the integer power splitting in
Lemma~\ref{lem:oneedge} to conclude that the class belongs to \(\cK\).
With two triangle relations, the path products
\eqref{eq:polynomial}--\eqref{eq:difference} force zero. Conversely
the construction of Lemma~\ref{lem:missing} gives a lift on a proper
graph by the van Kampen argument in Lemma~\ref{lem:real}.
For one branch each \(jl\) edge occurs in exactly one triangle of
that orbit. Their simultaneous collapse onto the two-edge graph is
equivariant, giving the required lift. This proves the second row
independently.

\section{Possible projections and prescribed comparisons}\label{sec:profiles}
Fix a triple \(S_0=\{H_i,H_j,H_l\}\). Let
\[
 \cV=\{y\in M_G:T_H y=0\ \text{for }H\notin S_0\},
        \qquad \cU_0=\sum_{H\in S_0}j_H V_H .
\]
At least one line is external, so \(\cV\subset\cT_G(M)\).

\begin{theorem}\label{thm:profiles}
For fixed \(x=\bock_G(m)\), allowing all choices of comparison data,
the functions of the \(p\) branches are exactly
\begin{equation}\label{eq:profileall}
 \ol R(r)=a+r y+\binom r2 d m,\qquad
 a\in M_G,\quad y\in\cV,\quad \Theta_{H_i}(y)=-c_i x .
\end{equation}
One internal condition suffices. We have
\(\dim_F\cU_0=p+3f\) and \(\dim_F\cV=2p+3f\).
For a fixed ordered pair of distinct branches the possible differences
for a given \(x\) form a coset of \(\cU_0\). The cosets for all \(x\)
partition \(\cV\).
\end{theorem}
\begin{proof}
The necessary conditions with all three internal directions follow
from \eqref{eq:polynomial}, \eqref{eq:internal} and the external
transfer calculation. A first slope \(y_0\) exists by the graph
construction. If \(y\) satisfies the three conditions, then
\(w=y-y_0\) has, on each internal line, \(T_Hw=N_v z_H\) for
\(z_H\in V_H\), by \eqref{eq:twoiso}. Now
\(T_H j_H z_H=N_v z_H\), while its other transfers vanish, using
the \(H\)-norm condition. Subtracting the three \(j_Hz_H\)'s leaves
an element of \(\cK\), contained in each \(j_H V_H\) by
\eqref{eq:twoiso}. Thus \(w\in\cU_0\).

Conversely, change a splitting lift \(A_i\) to \(z A_i\), where
\(N_P z=0\). Its order is still \(p\), and the slope changes by
\(j_{H_i}[z]\), since earlier factors only relabel \(z\).
Lemma~\ref{lem:real} realizes the new splittings, and the one edge
off the tree can supply any desired constant. Hence all slopes of
the coset \(y_0+\cU_0\) occur. If instead the three discs and two
tree comparisons are fixed, the splittings are fixed as well.
Changing just the third edge can only change the constant \(a\)
in \eqref{eq:profileall}.

The three transfers on \(\cU_0\) have image the direct sum of
the three norm images \(N_v V_H\), each of dimension \(f\) from
the regular blocks, and common kernel \(\cK\). This gives the first
dimension. For the second, use \eqref{eq:bock} to calculate in \(L\).
Each graph copy in \eqref{eq:graphneg} retains one alternating
coordinate and one relation among the three internal directions.
An induced augmentation term contributes only if its direction is
internal. Thus \(\dim_F\cV=2p+3f\).
For any one internal line, \(\Theta_{H_i}:\cV\to K_p\) is onto
since all \(x\) occur and \(c_i\ne0\). Its kernel contains
\(\cU_0\), so equality follows by dimension. This proves
\eqref{eq:profileall}. The difference for two branches is a nonzero
scalar times \(y\) plus a multiple of \(m\in\cU_0\), proving the
last assertion.
\end{proof}

\begin{corollary}\label{cor:fixedprofile}
Fix a realizable function in \eqref{eq:profileall} and a set of
branches. It is possible to choose data with this function bounding
on all the specified branches if and only if the function vanishes
there.
\end{corollary}
\begin{proof}
For one branch keep the splittings producing the desired slope
and the two tree comparisons. Compose as in the proof of
Theorem~\ref{thm:comparison}. The value zero at that branch fixes
the remaining constant. For two or more branches the difference
formula first forces \(x=0\). The resulting affine function has
two zeros and is identically zero. Pull back an original filling.
The empty set imposes no further condition.
\end{proof}

\subsection{Counterexamples with fixed comparisons}
We give three tests of the quantifiers. Use the constant parameter
sphere with value the template and the three template discs.
On \(B_0\) transport the template to a constant configuration by
Lemma~\ref{lem:template}. Loops of relative discs can now be inserted
on a comparison edge by adjunction and transported back. The returning
section and Proposition~\ref{prop:analytic} give the same examples in
the full solution space.

\begin{example}[A vanishing projection on every branch]\label{ex:vanish}
Take a nonzero \(w=(g-1)z\in M\). Insert the sphere represented by
\(w\alpha_1\) on one comparison and keep the other two constant.
At a given physical point each branch gives a translate of the
same nonzero sphere, so none bounds even at that point. Every value
in \(M_G\) is zero. The original family itself has a filling.
\end{example}

\begin{example}[Two fixed comparisons]\label{ex:fixed}
Let \(h=h_j\). For a line different from \(H_j\), the transverse
module \(V_H\) contains a regular block because \(f>0\). Lift a top
vector of that block to \(z\in M\), so that \((h-1)^2z\ne0\).
Put \(w=(h-1)z\) on \(ij\) as in Example~\ref{ex:vanish} and
keep \(il\) constant. The initial constant \(jl\) gives zero
projections on every branch. To bound, fix the \(j,l\) pages to be
zero. The representatives \(g_{ij}\) then run through \(H_j\) as
the branch varies. The required \(jl\) values at those two pages
are the negatives of the \(p\) translates \(h^a w\alpha_1\),
up to a common orientation. Since \(hw\ne w\) and \(p\) is prime,
these are pairwise distinct. Even at \(x=0\), arbitrary first and
second comparisons cannot be held fixed in the two-branch existence
assertion.
\end{example}

\begin{example}[Pointwise nullity without a continuous triangle]\label{ex:torus}
Keep the two tree edges constant and prescribe the last edge as
a family of disc loops over \(B_0\). With the chosen constant
trivialization, the classes of these loops include the direct
summand \(\pi_{k+4}X\) in
\[
 [S^{k+2}\wedge(B_0)_+,X]_*
 \cong\pi_{k+2}X\oplus(\pi_{k+3}X)^2\oplus\pi_{k+4}X .
\]
The splitting follows by suspending the product of the two circles.
Collapse the one-skeleton of \(B_0\) to get \(S^2\), smash with
\(S^{k+2}\), and compose with a nonzero root bracket of length \(k+3\).
For example take all \(n-1\) root letters once and add \(2p-1\)
further copies of the first, keeping a different terminal letter
unique. Its terminal tensor coefficient is one, and the root fibre
injects. This element restricts to zero at every point and on every
base loop, since the map into \(S^2\) is then null. Its top summand
is nonzero. Each branch projects isomorphically to the last edge
product \(B_0\), so no branch has a continuous triangle with these
specified edges.
\end{example}

\subsection{Comparison with the bottom returning class}
At \(k=n-1\) only the returning lattice \(L_\Z\) contributes a
simultaneous kernel. For completeness we give the corresponding
comparison test in this degree.
\begin{proposition}\label{prop:bottomtests}
Every class in \(J_{n-1}(\cQ)\) admits comparisons on the complete
graph of all directions, and any one prescribed triangle branch can
also be included. For a fixed triple, two branches using the same
comparisons force zero. In particular on the whole range
\(2\le k\le\kst\) the pullback to two
branches of the same comparison triangle is injective on the original homotopy
group in the sense of \eqref{eq:tablekern}.
\end{proposition}
\begin{proof}
Use \(Z_{G\sqcup\{*\}}\), which is \(n\)-connected and has
\(\pi_{n+1}=L_\Z\). Every returning class in the kernel is represented
there by a face. The commutator construction \eqref{eq:comm} for
\(L\) realizes it by an extension split on all lines. It can be taken
over \(L_\Z\), since the finite-group cohomology in positive degree
is killed by \(p^2\), so localization is an isomorphism, including
the restriction maps. The fundamental group lift over the complete
comparison graph, as in Lemma~\ref{lem:real}, annihilates the pulled-back
face class in \(H^2(T;L_\Z)\).

Here the section class on the three-dimensional \(T\) is therefore
trivial over the two-skeleton. By the same cellular argument as in
\eqref{eq:surface} the remaining filtration group is a quotient of
\(H^3(T;\pi_{n+2} Z_{G\sqcup\{*\}})\). Indeed a contraction on the
two-skeleton leaves one sphere per three-cell, and changes on the
two-cells add coboundaries. At \(p\) the latter coefficients have
weight \(n+1\) and reflection sign \(+1\). On the original surface
the class has reflection sign \(-1\) from weight \(n\), and has
order dividing \(p\). Its pullback is consequently zero. This
constructs actual comparisons. To include one branch, replace its
third edge by the composite through the other vertex.

For necessity use the integral disc extension, projected onto the
bottom returning lattice, in place of \(M\).
Equations \eqref{eq:steps}--\eqref{eq:power} still hold. The two
norm conditions put the commutator in \(\cT_H(L)\) after projection
to the line, and this group is killed by \(p\). Thus the binomial
coefficient calculation of \eqref{eq:internal} applies there.
The analogue of \eqref{eq:twoiso} for \(L\) follows from
\eqref{eq:Lconcl} and \eqref{eq:Z}. If both branches bound, the
commutator vanishes in \(L_G\), forcing the original face to vanish.
For every other degree in the stated range use
Lemma~\ref{lem:oneedge}, whose proof is independent of \(k\ge2\),
and Theorems~\ref{thm:range} and \ref{thm:comparison}.
\end{proof}

\appendix
\section{The multilinear translation lattice}\label{app:lie}
This appendix proves Proposition~\ref{prop:lattices}(i). We give
the integral argument because rational ranks and characters do not
determine the transfer kernel.

\subsection{Partition cochains and their fixed subcomplexes}
Let \(\Pi_a\) be the order complex of the proper nontrivial partitions
of an \(a\)-element set. Use reduced cochains over \(R\), including
degree \(-1\). Its cohomology is concentrated in degree \(a-3\),
of rank \((a-1)!\), and as a module for the symmetric group it is the
multilinear Lie lattice on odd letters. For the relation with the
partition complex see \cite{Robinson}.
We recall the signs. Removing the \(a-1\) atoms joining the last
letter to one other leaves a contractible poset by meeting with
the partition isolating the last letter and joining the rest.
Each removed atom has upper interval \(\Pi_{a-1}\).
This proves the rank and degree by induction starting with the empty
complex at \(a=2\). In a maximal chain, restore the endpoints and
read successive binary merges. For subtrees with \(u,v\) leaves,
multiply their graded bracket by \((-1)^v\) and the sign of the
shuffle of the two lists of earlier merges into their actual order.
Interchanging the subtrees has total sign exponent
\((u-1)(v-1)+u+v+1+uv\), which is even. Interchanging independent
merges changes sign. For three subtrees of sizes \(a_1,a_2,a_3\)
the cyclic bracket coefficients relative to the first are
\[
        1,\quad(-1)^{a_1a_2+a_1a_3},\quad
                (-1)^{a_1a_3+a_2a_3}.
\]
Thus the codimension-one coboundaries give cancellation or graded
Jacobi. All terminal brackets occur, proving the equivariant
identification by rank.

Write \(C,C_H,C_V\) in this appendix only for the reduced cochains of
\(\Pi_n,X_H=\Pi_n^H,V=\Pi_n^G\), respectively.
A translation-invariant partition of the regular \(G\)-set is a coset
partition. Hence \(V\) is the \(p+1\) lines, and its reduced cohomology
is \(E=R^{\cL}/R\mathbf1\) in degree zero, of rank \(p\).
For a line \(H\) there are \(p\) free orbits. Let \(O_H\) be the
orbit partition. Its complements among fixed partitions consist of
one transversal through the orbits and its translates. Indeed the
discrete meet allows at most one point of each orbit in a block,
and the indiscrete join forces a single orbit of such blocks.
There are \(p^{p-1}\) choices modulo common translation.

For clarity, the complement argument also applies to \(a>1\)
free orbits of one line. Among the noncomplements first contract
the subposet of partitions \(y\) with \(y\vee O_H<1\) by joining
with \(O_H\). Restore those with \(y\vee O_H=1,\ y\wedge O_H>0\)
in descending order. Below a new vertex \(y\) the part already
present contracts by \(z\mapsto z\vee(y\wedge O_H)\).
The join with \(O_H\) is still proper, so the image lies strictly
below \(y\). This proves contractibility without the complements.
Each complement has lower open interval \(\Pi_a\) and empty upper
open interval, since the subgroup is of prime order.
The relative stars therefore give cohomology in degree \(a-2\)
of rank \(p^{a-1}(a-1)!\). This calculation is consistent with the
fixed-partition description in \cite{AB}.

Put
\[
 b=(p-1)/2,\qquad T=(p+1)b,\qquad r=2b-1=p-2,\qquad
                 d=2T-2=n-3 .
\]
The only cohomology of \(C_H\) is \(B_H'=H^r(C_H)\) of rank
\(v_0=p^{p-1}(p-1)!\). The only cohomology of \(C\) is \(L\) in
degree \(d\). Here the symbol \(B_H'\) denotes a lattice.

\subsection{The line computation}
An element stabilizing a chain of partitions fixes each of its
vertices. The kernel of \(C\to C_H\) is consequently termwise free
over \(RH\). In Tate hypercohomology a bounded complex of projectives
contributes zero. This follows by filtering the total complex of a
complete resolution against its bounded cochain degree. Since \(H\)
acts trivially on \(C_H\) and \(d-r\) is odd, it follows that
\[
       \tH^0(H,L)=0,\qquad \cT_H(L)\cong B_H'/pB_H'
\]
with the transverse action. Likewise the kernel of \(C_H\to C_V\)
is termwise free over \(R W_H\) for \(W_H=G/H\).
After reduction modulo \(p\) this identifies \(B_H'/pB_H'\), up to
free summands, with \(\Omega^{-r}(E/pE)\).
Here \(\Omega\) is the kernel in a projective presentation.
One can obtain the shift by replacing both complexes by projective
resolutions, truncating below their cohomology and comparing the
kernels by Schanuel's lemma. The cone of the map is a bounded
projective complex up to homotopy, so only projective summands change.
The cyclic resolution has period two and \(r\) is odd.
The Jordan blocks over \(FW_H=F[y]/(y^p)\) now give
\begin{equation}\label{eq:lineV}
       \cT_H(L)\cong I_{FW_H}^{\,p}\oplus(FW_H)^f,\qquad
       f=(v_0-p(p-1))/p .
\end{equation}
The same description holds for \(H^1(H,L)\) by cyclic periodicity.

\subsection{The full group in three degrees}
Let \(S=\bigcup_H X_H\). The relative cochains off \(S\) are
termwise \(RG\)-free. Any two \(X_H\)'s meet exactly in \(V\), so
the reduced cochains \(C_S\) fit into the termwise exact sequence
\begin{equation}\label{eq:MV}
 0\longrightarrow C_S\longrightarrow C_V\oplus\bigoplus_H C_H
  \xrightarrow{(u,c)\mapsto(c_H|_V-u)_H}
                         \bigoplus_H C_V\longrightarrow0 .
\end{equation}
Compute \(\tH^i(G,L)\) by Tate hypercohomology of \(C_S\) in degree
\(d+i\). For the middle and right complexes in the needed degrees
\(2T-3,\ldots,2T\) we may use ordinary hypercohomology, since the
cohomology degrees of those complexes are at most \(r<2T-3\).

Choose coordinates \(X,Y\) in integral degree two dual to a splitting
\(G=H\oplus W_H\), with \(Y=\ell_H\) zero on \(H\).
Put \(P_j=F[X,Y]_j\) for ordinary polynomial degree \(j\), zero
for \(j<0\). Suppress the factor \(E/pE\).
The two cyclic resolutions give positive degree groups for \(C_V\)
of the form
\[
       2u:\ P_u,\qquad 2u+1:\ \omega P_{u-1}.
\]
If the degree-one mod \(p\) generators are \(\xi,\eta\) with
Bocksteins \(X,Y\), then \(\omega\) reduces to \(X\eta-\xi Y\).
This follows by applying the Bockstein to \(\xi\eta\) in the tensor
product resolution. A change of oriented coordinate basis rescales
\(\omega\) by a unit.

We determine the image of a line complex in these groups.
For \(C'=C_H,C_V\) the \(H\)-action is trivial. Its cochain resolution
has one degree-zero term and pairs of adjacent terms with differential
\(p\) from \(2\nu-1\) to \(2\nu\). Quotient at the right term of
each pair gives a natural decomposition
\begin{equation}\label{eq:hyper}
 \mathbb H^j(G,C')\cong\mathbb H^j(W_H,C')
       \oplus\bigoplus_{\nu\ge1}\mathbb H^{j-2\nu}(W_H,C'/p).
\end{equation}
The relative complex for \(C_H\to C_V\) is transverse free and
acyclic above \(r\). Split off its top acyclic pairs successively.
Consequently the map on transverse hypercohomology is an isomorphism
above \(r\), onto at \(r\), and has zero source below \(r\), over
\(R\) and \(F\). For the positive pairs of \eqref{eq:hyper}, index
\(\nu\) on the right corresponds in even degree to
\(X^\nu Y^{u-\nu}\) and in odd degree to
\(\omega X^{\nu-1}Y^{u-\nu}\), as seen by reduction at the right
term of each pair. Thus the two images are
\begin{equation}\label{eq:jets}
           \ell_H^b P_{u-b},\qquad
               \omega\ell_H^{b-1}P_{u-b}.
\end{equation}
The even map is injective. In odd degree the sole possible kernel
is at transverse degree \(r\), where the source is
\((B_H'/pB_H')^{W_H}\) of dimension \(p+f\) and the critical image
has dimension \(p\). Its kernel therefore has dimension \(f\).
In these degrees the source groups are elementary abelian, also
for the unpaired term in \eqref{eq:hyper} by cyclic periodicity.

For \(a\ge0\) the diagonal evaluation of \(P_j\) modulo the powers
\(\ell_H^a\) has kernel the multiples of
\(\prod_H\ell_H^a\). For \(j\ge a-1\) its rank is
\(\min(j+1,(p+1)a)\). This proves all the interpolation statements
needed in \eqref{eq:MV}. Specifically, at \(2T-2,2T\) the preceding
odd degrees use \(P_{T-3},P_{T-2}\) with truncation \(b-1\), both
surjective. The common even polynomial must be divisible by all
\(\ell_H^b\). At \(2T-1\) the preceding \(P_{T-1}\) fills the
truncations of order \(b\) exactly. The common odd polynomial has
remaining degree \(T-2-(p+1)(b-1)=p-1\), with a further \(f\) kernel
dimensions for each line. Restoring \(E/pE\) in the common polynomial
terms gives
\begin{equation}\label{eq:computed}
 \tH^0(G,L)=0,\qquad H^2(G,L)\cong
       (E/pE)\otimes F\!\cdot\!\prod_H\ell_H^b,\qquad
 \dim_F H^1(G,L)=p^2+(p+1)f .
\end{equation}

\subsection{Passage to actual lattices}
Since \(H^2(H,L)=0\), the page sequence gives a surjection
\(\Ext^1_{RG}(D_0,L)\to H^2(G,L)\). By \eqref{eq:graph} its source
is a quotient of \(\Hom_{RG}(U_\Gamma,L)\). Choose \(p\) maps sending
the graph extension class to a basis in \eqref{eq:computed}.
The resulting map \(\phi_0:U_\Gamma^p\to L\) induces an isomorphism
on the middle group of \eqref{eq:comm} for each line, by injectivity
of the composite for both lattices and equality of the dimensions
in \eqref{eq:lineV}. On projecting to the augmentation blocks of
\eqref{eq:lineV} the line map is therefore invertible modulo \(y\).
It is invertible on these blocks by Nakayama's lemma. The complement
is free over \(FW_H\). For each of its free generators choose
\(z\in L\) of zero \(H\)-norm representing it, and send
\(h-1\in I_{RH}\) to \(z\). Induce this map to \(G\).
Its other line restrictions have free source and hence contribute
nothing to \(\cT\). This constructs
\[
 \phi:S_1=U_\Gamma^p\oplus
          \bigoplus_H(\Ind_H^G I_{RH})^f\longrightarrow L
\]
inducing isomorphisms on every \(\cT_H\) and on \(H^2(G,-)\).
It is injective on \(H^1(G,-)\), since the source is detected on
lines. By \eqref{eq:computed} the dimensions agree.

Add an \(R\)-split coinduced embedding \(S_1\to P_1\) with \(P_1\)
finite free over \(RG\). The cokernel \(C_1\) of the combined map
to \(L\oplus P_1\) is an \(R\)-lattice. The exact sequences give
\(\tH^0(G,C_1)=H^1(G,C_1)=0\) and hence
\(\tH^0(G,C_1/p)=0\).
An \(FG\)-module whose invariants are all norms is free. Choose norm
preimages of an invariant basis. The resulting map from a free
module is injective on its socle and thus injective, since every
nonzero module over this finite \(p\)-group has a fixed vector.
The free module is injective over the finite group algebra, so it
splits off and the complement has no invariants. Lifting this basis
over \(R\) proves \(C_1\) free. Thus
\(S_1\oplus C_1\cong L\oplus P_1\).

For cancellation, the quotient \((D_0)_G\cong R^p\) follows from
surjectivity of \(\bigoplus_H H\to G\) in first homology.
The contracted edges in \eqref{eq:graph} map to its basis.
Thus \(U_\Gamma\subset(I_{RG})^p\), with \(R\)-split inclusion in
\((RG)^p\). The induced augmentation ideals similarly embed in
\(I_{RG}\). None of their sum can have a free summand, since a
retraction to \(RG\) would extend to the ambient free module by
coinduction and would map the indicated submodule into \(I_{RG}\).
The ring \(RG\) is local, by reduction modulo \(p\) and lifting units
by the determinant over \(R\). Each free rank-one summand of \(P_1\)
therefore has an invertible component through \(C_1\) in the composite
giving its identity. Split it off on both sides and repeat.
This proves the actual decomposition of Proposition~\ref{prop:lattices}(i).

\section{The higher full-support bracket lattices}\label{app:weights}
We prove Proposition~\ref{prop:lattices}(ii), including the integral
step at the weight divisible by \(p\). Throughout this appendix
\(R=\Z_{(p)}\). For a partition of a label set, the join is taken
in the order from finer to coarser. A connected word has indiscrete
join of its edge partitions. Calculations below split by this join.

\subsection{An equivariant complex of flags}
For a finite set \(A'\) and a partition \(P\) put
\[
 r(P)=|A'|-\#P,\qquad
 L(P)=\langle e_i-e_j:i,j\text{ in a common block of }P\rangle_R.
\]
Let \(\mathcal F(A')\) have one orientation line \(\det L(P)\)
for each strict flag \(0=P_0<\cdots<P_k=P\ne0\).
Give it weight \(r(P)\), step number \(k\) and homological degree
\(k-3r(P)\). The differential deletes an interior \(P_i\) with sign
\((-1)^i\). Include a unit in weight zero.

For two flags of \(k,l\) steps ending at \(P,Q\), set the product
to zero unless \(r(P\vee Q)=r(P)+r(Q)\). In case of equality
\(L(P\vee Q)=L(P)\oplus L(Q)\) integrally, since each difference
in a join block is a sum along a path of differences in the two
partitions. Shuffle the two lists of steps, taking the current join
at every step. The direct sum makes each step strict. Orient by
the exterior product in the order \(P,Q\) and multiply each term
by its shuffle sign and \((-1)^{3r(P)l}\).
Deleting between steps from different flags cancels the reversed
shuffle. Consecutive steps of one flag give its differential with
the Leibniz sign for the shifted degrees. For three factors either
the total rank is additive or both products vanish. In the former
case the two expansions give the same triple shuffles. Interchanging
two flags gives the graded commutativity sign, including interchange
of the two orientation lines. This defines an equivariant differential
graded algebra.

For a fixed endpoint the unshifted flag complex is the reduced
chain complex of \((0,P)\) shifted up by two. It can also be taken
as chains of \([0,P]\) relative to chains missing either endpoint.
For a product of intervals the relative shuffle map gives the tensor
product calculation. Indeed the bottom and top elements in each factor occur at the
start and end of a chain whenever they occur at all. A chain missing
a product endpoint therefore projects in at least one factor to a
chain missing the corresponding endpoint. The shuffle map, the
Alexander--Whitney map and the natural prism homotopy consequently
pass to these relative complexes.

Order the points. In a block on \(a\) points, join each nonminimal
point to one smaller point and multiply these one-step flags by
increasing larger endpoint. These products form an integral basis
of homology, in \(a-1\) steps. To verify this, remove the atoms
joining the largest point to another as in Appendix~\ref{app:lie}.
In the relative summand through one removed atom only shuffles
starting with its incident edge survive. Deleting this step leaves
the smaller tree product up to a unit sign. Induction beginning at
two points proves the assertion. Products over blocks give the
increasing forest basis.

Write \(e_{ij}\) for the one-edge class oriented by \(e_i-e_j\).
Its degree is even, \(e_{ji}=-e_{ij}\), its square is zero and
\begin{equation}\label{eq:arnold}
             e_{ij}e_{jk}+e_{jk}e_{ki}+e_{ki}e_{ij}=0 .
\end{equation}
The three exterior orientations agree and the shuffled flags cancel
in pairs. Sorting by larger endpoints and using \eqref{eq:arnold}
at any equal pair strictly lowers the lexicographic endpoint sequence
when a rewrite is needed. Equal edges give zero. Thus these relations
reduce to the increasing forest basis and suffice.

\subsection{The bar calculation}
At fixed positive weight \(w\) use the reduced bar complex with words
\([f_1|\cdots|f_s]\) of positive-weight flags. Add \(3w\) to the
total degree and denote the resulting index by
\(I=\sum k_i+s\). With
\(\epsilon_i=\sum_{j<i}(|f_j|+1)\), the two differentials are
\[
 f_i\mapsto\partial f_i\quad\text{with sign }(-1)^{\epsilon_i+1},
 \qquad
 f_i|f_{i+1}\mapsto f_i f_{i+1}
                   \quad\text{with sign }(-1)^{\epsilon_i+|f_i|}.
\]
The differential lowers \(I\) by one and preserves the total join.
Filter by number of factors. First take internal homology and then
the differential merging adjacent factors. Each factor now has the
increasing forest basis. Filter a concatenated word of fixed length
by the sequence of its larger endpoints before keeping track of cuts.
A merge requiring a rewrite gives lower sequences and so vanishes
in the associated quotient. Cuts are compulsory wherever the endpoints
do not increase. All other cuts are optional. If any optional cut
exists, inserting it when absent with the inverse unit sign of its
removal and sending words with it present to zero contracts this
complex. The signs at other cuts cancel by the square-zero relation.
The surviving words have weakly decreasing larger endpoints, with
each letter a separate factor. This argument also works for the
weighted letters below, including odd letters, since their reductions
preserve length and lower the same order.

In the ordinary complex there are \(w\) letters, and only \(I=2w\)
survives. The filtrations are bounded and all surviving modules
are \(R\)-free. The dual of the top homology is
\begin{equation}\label{eq:dualbar}
          H_{2w}(\overline B(\mathcal F(A'))_w)^*
                           \cong\cU(A')_w .
\end{equation}
Indeed the last kernel after internal homology is the intersection
of the kernels of adjacent edge multiplications. In the dual this
imposes the images of their transposes. Lower homology vanishes, so
the relevant image has torsion-free quotient in the next chain group,
giving exact dualization. A disjoint pair imposes the graded
commutator, while the three cyclic orientations in \eqref{eq:arnold}
impose differences of the corresponding graded commutators. These
are exactly the triple relations of Section~\ref{sec:roots}.
A square vanishing on the flag side imposes no square relation on the
dual side. The argument holds separately for each total join.

\subsection{Flags fixed at every vertex}
Put \(A'=G\), \(w=n+t\), \(1\le t\le2p-4\), and restrict to connected
total join. Write \(C_*\) for this bar complex. For a line \(H\)
take \(C_*^{[H]}\) spanned by those bar basis vectors for which
\emph{each vertex of each flag} is \(H\)-fixed. These form a
subcomplex, since deletion and shuffled joins preserve this property.
They need not span the invariant module. Stabilizers act trivially on
orientation lines because they have odd order. Orient basis orbits
consistently. A positive-weight \(G\)-fixed partition has weight
\(n-p\) or \(n-1\). Since \(n<w\le n+2p-4<2(n-p)\), no bar basis
element at this weight is fixed by the full group. Thus there is
a degreewise split sequence
\begin{equation}\label{eq:disjoint}
 0\longrightarrow\bigoplus_{H\in\cL}C_*^{[H]}
    \longrightarrow C_*\longrightarrow J_*\longrightarrow0
\end{equation}
in which \(J_*\) is termwise free over \(RG\), and \(C_*^{[H]}\)
is termwise free over \(R[G/H]\).

To compute the fixed complexes, allow \(m\) free orbits of one line
and give each orbit a phase \(v\in F\). A fixed partition groups
the orbits as follows. Either a block takes one point from each
of \(a\) orbits and its translates give \(p\) aligned blocks, or
one block combines the \(ap\) points of these orbits. Indeed each
block has stabilizer trivial or the whole line. For the aligned
type the lower interval is an ordinary partition lattice on \(a\)
points, of weight \(p(a-1)\) and homology in \(a-1\) steps with
rank \((a-1)!\). For the combined type the weight is \(ap-1\),
and the complement argument of Appendix~\ref{app:lie} gives homology
in \(a\) steps, of rank \(p^{a-1}(a-1)!\). For \(a=1\) the latter
is a single step.

The fixed flag homology has the following generators.
\[
\begin{array}{c|ccc}
 \text{one-step generator}&\text{weight}&\text{steps}&\text{parity}\\ \hline
 a_{ij}^s:\ (i,v)\sim(j,v+s)&p&1&\text{even}\\
 b_i:\ \text{collapse orbit }i &p-1&1&\text{odd}.
\end{array}
\]
Orient a matching by the exterior product of its \(p\) directed
differences in phase order, and a mark by
\(\bigwedge_{v=1}^{p-1}(e_{iv}-e_{i0})\). Phase translations preserve
these orientations, and \(a_{ji}^{-s}=-a_{ij}^s\).
For each increasing forest on the orbit indices put arbitrary phases
on the edges and optionally mark the least vertex of each component.
Use the mark's own index as its larger endpoint. Products in increasing
order form a basis. In a component without a mark the tree determines
the alignment, so the ordinary basis applies. For a marked component,
pass to the relative stars of the complementary transversals.
Only the shuffles with the mark last survive. Each preceding flag
is the ordinary tree basis on its transversal. Orientations differ
by units since the difference lattices are integral direct sums.
Different components use the product of intervals.

The quadratic reductions again suffice. Equal marks vanish.
Two matchings of the same pair of orbits have nonadditive rank,
even for different phases, since then \(2p-1<2p\).
Two matchings with different lower endpoints and the same larger
one determine an alignment of three orbits and obey
\eqref{eq:arnold} in that alignment. For a mark and a matching,
\[
                   a_{ij}^s b_i=a_{ij}^s b_j .
\]
After projection to the transversal star the same flag remains,
and in the quotient by the matching the two difference lattices
are identified by an even phase shift. The relation lowers the
mark to the smaller endpoint. All reductions preserve the numbers
of marks and matchings. The preceding cut contraction therefore
applies. With \(a\) marks and \(b\) matchings the surviving indices
satisfy
\begin{equation}\label{eq:ab}
                 w=(p-1)a+pb,\qquad I=2(a+b).
\end{equation}
All are even, so no further differential can occur. For each \(I\)
there is a single bar length \(I/2\).

\subsection{The resulting permutation modules}
For the connected total join on \(p\) orbits, \(b\ge p-1\).
Substituting in \eqref{eq:ab} leaves exactly
\begin{equation}\label{eq:critical}
 (t,a,b)=(p-2,2,p-1),\quad(p-1,1,p),\quad(p,0,p+1),
\end{equation}
with the last triple allowed only for \(p\ge5\).
Indeed for \(t<p\) the smallest possible \(a=p-t\) gives \(b=t+1\).
Adding \(p\) marks costs \(p-1\) matchings. For \(t=p+s>p\)
the maximal \(b=s+2\le p-2\).
For each \(w\) there is at most one homology index in a fixed
subcomplex. A bounded complex of free \(R[G/H]\)-lattices with
free \(R\)-homology at one index splits into contractible pairs
and that homology, which is itself free over \(R[G/H]\).
From the bottom use projectivity to split surjections. From the
top use relative injectivity of a free group lattice for \(R\)-split
inclusions, since it is coinduced. The required inclusions split
over \(R\) by freeness of the boundaries and the homology.
Projectives over \(R[G/H]\) are free by locality.

In \eqref{eq:disjoint} quotient out the contractible summands just
found. Each remaining degree is \(P_i\oplus J_i\) with \(P_i\) a
sum of \(R[G/H]\)'s in even degrees and with zero differential
on \(P_i\). Let \(Z_i\) denote cycles. Below the unique top homology
of the whole complex the differentials onto cycles give
\[
 J_i\twoheadrightarrow Z_{i-1},\qquad
 Z_i=P_i\oplus\ker(J_i\longrightarrow Z_{i-1}).
\]
The kernels of free presentations of \(R[G/H]\) and
\((h-1)RG\) alternate between \((h-1)RG\) and \(N_HRG\cong R[G/H]\),
up to free summands. For any free surjection onto a sum of these
cyclic modules and free modules, lift one standard generator of each.
Their residue classes modulo the maximal ideal are independent
and extend to a basis. Subtract their combinations from other
basis elements to kill the remaining images. This reduces the
kernel to the indicated presentations plus free modules.
Starting at the bottom, only \(R[G/H]\) and free modules remain
at the even top index \(2w\). They are self-dual, so
\(\cU(G)_w^{\con}\) is a permutation lattice by \eqref{eq:dualbar}.
Outside \eqref{eq:critical} it is free.

Every edge is primitive for a graded coproduct on \(\cU\), since
the defining relations are primitive. Write \(S_0\) for the
antipode and \(Y_0\) for multiplication by weight. The operator
\(\mathcal D=\mu(S_0\otimes Y_0)\Delta\) sends an edge word to the
left-nested bracket in the given order. Indeed \(\mathcal D(t)=t\)
for an edge, and expansion of \(\Delta(ft)\) for positive weight
\(f\) gives \(\mathcal D(ft)=[\mathcal D(f),t]\) by the antipode
identity. On a weight-\(w\) primitive it is multiplication by \(w\).
If \(p\nmid w\), \(\mathcal D/w\) projects equivariantly onto \(M_t\).
Direct summands of the permutation lattice above are sums of the
same types. Each of \(RG,R[G/H]\) has local endomorphism ring.
In a decomposition of its identity through two complementary
summands one composite must be invertible, so that block can be
split off and cancelled inductively. This proves the assertion
except at \(t=p\) and for the multiplicities.

\subsection{The divisible weight}
Suppose \(p\ge5,\ r=p+1,\ w=pr\). Let \(\ts_j\) be the bracket
part of \(\cU(G)\) in weight \(j\) on all supports.
Filter products by the number of bracket factors. In the associated
graded we have the graded symmetric algebra on the \(\ts_j\).
Here is the integral justification. Choose ordered homogeneous
\(R\)-bases compatible with the support decomposition. Interchanging
adjacent factors costs a bracket with one fewer factor, and an odd
square is half a self-bracket. This gives spanning. Over \(\Q\)
the algebra is the enveloping algebra of the graded Lie algebra on
edges with the indicated Lie relations. The ordered monomials
are independent by the graded Poincar\'e--Birkhoff--Witt theorem
\cite{Petracci}.
Equivalently, sorting triples gives the graded Jacobi ambiguity,
and the repeated odd cases reduce by the self-bracket rule and
\([x,[x,x]]=0\) for odd \(x\). The rational independence proves
independence for our \(R\)-bases. This argument also shows that the
filtration is compatible with total join.

For weight projection \(P_i\) put
\[
 R_i=\mu(P_i\otimes P_{w-i})\Delta,\qquad 1\le i<w .
\]
On the associated component for a weight partition
\(\lambda=(\lambda_1,\ldots,\lambda_a)\), this acts by the scalar
\[
          c_i(\lambda)=[z^i]\prod_{j=1}^a(1+z^{\lambda_j}).
\]
Each factor is primitive and the reordering sign cancels the
coproduct sign. In \(F[z]\) combine \(p\) equal parts into one
of \(p\) times the weight until all multiplicities are less than \(p\).
A remaining smallest part less than \(w\) would give a nonzero
intermediate coefficient. Since \(p^2\nmid w\), all intermediate
coefficients vanish modulo \(p\) precisely for \((w)\) and \((r^p)\).

Take the ordered product \(T=\prod_{i=1}^{w-1}(1-R_i^{p-1})\).
No commutativity assumption on the operators is needed.
Its scalars on the filtration quotients are congruent to one on
these two partitions and zero on all the others. Products of
sufficiently high powers of the corresponding linear polynomials
annihilate \(T\), since the filtration is finite. The polynomials
for the two residue classes are coprime over \(R\). Chinese remaindering
gives a polynomial idempotent in \(T\) retaining exactly the first
class of scalars. Its image \(E_0\) on the connected summand has
two filtration quotients, giving an exact sequence
\begin{equation}\label{eq:twolayers}
 0\longrightarrow M_p\longrightarrow E_0\longrightarrow
          S_1=(\Sym^p\ts_r)^{\con}\longrightarrow0 .
\end{equation}
Here \(r\) is even. The middle module is a direct summand of the
permutation lattice just calculated.

The last module also has a permutation basis with stabilizers
trivial or lines. In fact a weight-\(r\) bracket uses at most
\(p+2<2p\) labels. A nontrivial stabilizer requires its support to
be one coset of a line. On this single orbit every nontrivial fixed
partition has weight \(p-1\), which does not divide \(p+1\).
The bar complex in weight \(r\) is therefore termwise free on the
line, and the single-homology argument gives free top homology.
Projection by \(\mathcal D/r\) is valid. Induce from each support
to obtain a support-homogeneous free \(RG\)-basis of \(\ts_r\).
The degree-\(p\) monomials in this basis form a permutation basis
with no globally fixed monomial, since each basis orbit has size
\(p^2\). The connected join selects whole orbits.

\smallskip\noindent\emph{A cyclic coproduct.}
Fix \(H=\langle h\rangle\). On
\(\overline{\cU}=\cU(G)\otimes F\) use the \(p\)-fold coproduct,
with target operator
\[
 \gamma(u_0\otimes\cdots\otimes u_{p-1})
   =\pm hu_{p-1}\otimes hu_0\otimes\cdots\otimes hu_{p-2},
\]
where the sign moves the last factor past the others.
Graded cocommutativity gives
\(\Delta^{(p)}(hf)=\gamma\Delta^{(p)}(f)\).
Apply \(h^{-j}\) at position \(j\) to conjugate this to cyclic
permutation with the graded sign. On a homogeneous tensor basis,
nonconstant tuples are free orbits, and a constant tuple has positive
cyclic sign. Thus the degree-zero Tate quotient of the target
is identified with \(\overline{\cU}\), with weights divided by \(p\).
The inverse on a \emph{homogeneous} element \(u\) is
\begin{equation}\label{eq:homogeneous}
       u\longmapsto
          [\,u\otimes hu\otimes\cdots\otimes h^{p-1}u\,].
\end{equation}
Extend linearly over the weights. Within one weight mixed basis
tuples occur in norms and scalars satisfy \(a^p=a\). The homogeneous
qualification matters. For \(1+x\) with \(x\) an odd edge, a tensor
with \(x\) in positions zero and \(p-1\) acquires a minus sign on
rotation, so the unseparated diagonal need not even be invariant.
For homogeneous products the correction in the identification is
\((-1)^{\binom p2 |u||v|}\) from interleaving the two strings.

Reduce the integral invariant first and use this quotient to define
\[
    \theta_H:\tH^0(H,\cU(G)_w)\longrightarrow\overline{\cU}_{r}.
\]
Every positive-weight invariant primitive maps to zero, because
only one output position is of positive weight in each term.
We show that \(\theta_H\) is injective on the connected summand.
Write \(ik\) for phase \(k\) in orbit \(i\), where \(h\) increases the
phase by one. For \(i>j\) take the invariant product
\[
      A_{ij}^s=\prod_{k=0}^{p-1}t_{ik,j(k+s)} .
\]
The edges are disjoint, and cyclically reordering \(p\) odd factors
has positive sign. The analogous map at weight \(p\) sends this to
\(\sum_k t_{ik,j(k+s)}\). Indeed the surviving assignments send
one edge to each position and each next edge is the translate of
the previous one. The \(p\) cyclic choices all have positive sign.

Take products of \(r\) such matchings in weakly decreasing order
of the larger orbit endpoint. Their images are the corresponding
products of these sums up to a common sign. They are independent
even before the connected restriction. Delete all points of the
largest orbit except phase zero. Every letter with this larger
endpoint becomes the unique edge \(t_{i0,js}\) marking \(j,s\).
These letters form an initial word in the free tensor factor of
\eqref{eq:normal}, including the possibility of an empty word.
The remaining factors involve only lower orbits, so induction on
the number of orbits proves independence.

For the dimension check, the connected algebra is already a permutation
lattice with no full-group stabilizer. The dimension of its line
Tate quotient therefore equals the trace of \(h\) on this lattice.
Use the alternating trace on the connected flag complex
\eqref{eq:dualbar}, where only the flags fixed at every vertex
contribute. The surviving indices are even. At \(t=p\),
\eqref{eq:critical} allows exactly \(r\) matchings and zero marks.
The cut contraction counts one surviving word per weakly decreasing
matching sequence with connected join. These are exactly the independent
images just constructed. This proves injectivity without requiring
a coproduct comparison on the bar complex.

It follows that \(\tH^0(H,M_p)\to\tH^0(H,E_0)\) is zero.
Indeed invariant brackets are primitive, and a norm preimage in the
connected algebra projects to one in \(E_0\). Thus
\(\tH^0(H,E_0)\to\tH^0(H,S_1)\) is injective. Both groups are free
over \(F[G/H]\), coming from the \(R[G/H]\) blocks for this line.
Reduction modulo the transverse augmentation ideal still has full
column rank. Otherwise a nonzero constant linear combination reducing
to zero, multiplied by the transverse norm, would contradict injectivity.
There is therefore a unit minor over \(R[G/H]\) covering every
source block of this type. Cancel these blocks in \eqref{eq:twolayers}
line by line. The cancelled blocks have zero Tate groups at other
lines, so the remaining injections persist. The remaining source
is free and the target is permutation. Taking the kernel as in the
free presentation calculation proves that \(M_p\) is a sum of free
modules and \(\Ind_H^G I_{RH}\).

\subsection{Multiplicity and a numerical check}
We compute the multiplicities for completeness. Let \(g\ne0\) act
on \(m\) free orbits. Without a support restriction the trace series
for the associative algebra is
\begin{equation}\label{eq:trace}
 F_m(z)=\sum_{j\ge0}\tr(g\mid\cU(mp)_j)z^j
                   =\prod_{i=0}^{m-1}(1-z^{p-1}-pi z^p)^{-1}.
\end{equation}
Here \(\cU(mp)\) means the algebra on those \(mp\) labels.
As above, alternating trace retains only fixed flags and the
surviving homology has even index. At larger endpoint \(i+1\)
one has one mark and \(pi\) phased matchings, in any word at that
endpoint. This proves the product.

Over \(\Q\) the graded symmetric algebra calculation gives
\[
 [z^w]\log F_m(z)=
       \sum_{ej=w}\frac{(-1)^{j(e-1)}}{e}
                           \tr(g^e\mid\ts_j(mp)).
\]
Let \(\Delta_0^p f=\sum_{m=0}^p(-1)^{p-m}\binom pm f(m)\).
If \(p\nmid w\), each \(g^e\) generates the same line, so its trace
uses supports that are unions of whole orbits. The difference retains
exactly full support. For \(e>1\) there are too few letters to connect
all \(n\) labels. On the left, each pair in \eqref{eq:ab} contributes
\[
 \frac{\binom{a+b}b}{a+b}\,
      \Delta_0^p\!\left(\sum_{i=0}^{m-1}(pi)^b\right).
\]
For \(b<p-1\) this vanishes by degree. Using
\(\Delta_0^{p-1}j^{p-1}=(p-1)!\) and
\(\Delta_0^{p-1}j^p=(p-1)!\binom p2\) gives, after division by
the trace \(p\) of one \(R[G/\langle g\rangle]\), the multiplicities
\[
 \frac{p^{p-1}(p-1)!}{2}\quad(t=p-2),\qquad
          p^{p-1}\binom p2(p-1)!\quad(t=p-1).
\]

For \(w=pr\), \(r=p+1\), \(p\ge5\), the term \(e=p\) must be
subtracted, since \(g^p=1\) and the difference now only requires
the support to meet every orbit. Larger multiples of \(p\) have
\(j\le r/2\) and cannot meet all \(p\) orbits. By \eqref{eq:normal}
the dimension of \(\ts_r(mp)\) is a sum over \(0\le j<mp\)
of free graded Lie dimensions on \(j\) letters. Their leading term
is \(j^r/r\), with remaining degree at most \(r/2\), by the same
logarithm applied to \((1-jz)^{-1}\). Lower terms have zero
\(p\)-th difference after summing. Thus the trace on \(M_p\) is
\[
 \frac{1}{pr}\Delta_0^{p-1}
           \left(\sum_{i=0}^{p-1}\big((pj)^r-(pj+i)^r\big)\right)
\]
with difference variable \(j\). Only its \(j^p,j^{p-1}\) terms
remain. Each induced augmentation block for this line has trace
\(-p\), hence its multiplicity is
\[
 f'_p=p^{p-2}(p-1)!
       \left(\binom p2^2+\frac12\sum_{i=0}^{p-1}i^2\right).
\]
For \(p=5\) this gives \(345000\) copies per line.

Finally the rank at weight \(n+1\) follows by fixing a terminal
singleton in the two possible multidegrees,
\[
 d_1=(n-1)n!/6+\binom{n-1}{2}n!/4,\qquad
 M_1\cong(RG)^{(d_1-p(p+1)a_p)/n}\oplus
                   \bigoplus_H R[G/H]^{a_p}.
\]
At \(p=3\), \(d_1=3024000\), \(a_3=9\) and the free multiplicity
is \(335988\). For \(p\ge5\), \(a_p=0\). This finishes the proof of
Proposition~\ref{prop:lattices}(ii). For this weight every individual
transfer on the integral full-support face lattice is injective.
The norm on a permutation lattice sends an orbit representative to
its orbit sum times the stabilizer order, so it is injective on
coinvariants. Use \(N_HT_H=N_G\) and \(j_HT_H=p\) to pass from the
localized statement to the integral one.

\section{Restriction and descent in degree \texorpdfstring{\(n\)}{n}}\label{app:tables}
We distinguish detecting a zero class from asking whether several
specified classes have one common preimage. Throughout this appendix
put \(P_U=\pi_n\cP_U,\ Q_U=\pi_n\cQ_U\). For either diagram \(T=P,Q\)
let \(\mathcal M(T)\) be the tables \((z_H)_{H\in\cL}\) with a common
pullback to \(T_0\), each \(z_H\) fixed by deck transformations of
\(B_H/B\), including the transport of labels. These are conditions
on homotopy classes. No equality of specified representatives or
interior fillings is required.

Let \(V_U^{\rm bg}\subset P_U\) consist of the classes for which
every proper background deletion is zero. Precisely, for
\(A'\subsetneq G\), pull back to
\(B_{U\cap\Stab(A')}\), retain \(A'\) and solve again, and require
the resulting class to vanish. Put
\[
            c_p=\tfrac12 (p-1)!\,p^{p-2}(p-1),\qquad
     a_3=9,\qquad a_p=0\quad(p\ge5).
\]
\begin{theorem}\label{thm:tables}
Restriction gives
\begin{equation}\label{eq:descent}
 P_G\cong\mathcal M(P),\qquad
 0\longrightarrow Q_G\longrightarrow\mathcal M(Q)
               \xrightarrow{\mathfrak o} K_p\longrightarrow0 .
\end{equation}
If even one line is omitted, the restriction on each of \(P_G,Q_G\)
has nonzero kernel. More precisely, for \(s\ge1\) chosen directions
\(S\) the kernel on \(V_G^{\rm bg}\) is \(F^{(p+1-s)c_p}\).
For \(s\ge2\) let \(\mathcal A_S\) be the corresponding tables of
classes in \(V_H^{\rm bg}\) with common pullback to \(B_0\).
Then
\begin{equation}\label{eq:tables}
 \mathcal A_S/\mathrm{res}(V_G^{\rm bg})\cong
       F^{s(p-1)c_p}\oplus F^{(p+1-s)a_p}.
\end{equation}
Requiring deck invariance removes exactly the first summand.
Allowing proper supports in an original preimage does not change
the answer for these tables.
\end{theorem}

\subsection{Splitting the diagram}
In \eqref{eq:surface} at \(k=n\) both differentials vanish by the
same arguments as in Section~\ref{sec:range}. The vertex differential
uses reflection on \(A\), transfer on the proper supports, and
vanishing below the first returning degree on the full returning
support. The image of \(\pi_n\Gamma Z_G\) is precisely
\(V_U^{\rm bg}\). Indeed it injects on all three filtration quotients
and carries coherent nullhomotopies for proper deletions.
Conversely the individual deletions in the definition detect all
proper-support coordinates in the vertex quotient, by projection
to each orbit on its stabilizer cover. Subtract a full-support lift
of the surviving vertex. Repeat for edges and faces using the
cellular Shapiro identification. This proves the assertion including
the equivalence with coherent deletion data.

To see the direct sum simultaneously for all covers, choose one
representative \(A'\) of each proper-stabilizer orbit and write
\(K=\Stab(A')\). Over \(B_K\) compress the retained points into
a small ball and place the omitted points in a disjoint ball by a
circle family realizing their permutation, constant if \(K=0\).
The new reference has all pair degrees zero on \(B_0\), so fix a
homotopy to the given reference by Lemma~\ref{lem:template}.
Over \(B_U\) pull this construction to
\(B_U\times_B B_K\) and use the parameter transfer of
Lemma~\ref{lem:vertex} to the first factor. It identifies the orbit
contribution with
\begin{equation}\label{eq:proporbit}
        \pi_n\Gamma_{B_U\times_B B_K}
                         (\operatorname{pr}_2^* Z_{A'}).
\end{equation}
In fact on a lifted cell this is exactly the sum over sheets of the
coefficient inclusions of Lemma~\ref{lem:support}. Together with the
\(G\)-stable supports it gives an isomorphism on successive filtration
quotients, hence on the groups. The same construction works with
the returning label. Use the based section for the background
summand and the total fibre for the full returning support, giving
a triangular splitting with identity diagonal on coefficients.
All choices over \(B_K\) are pulled back consistently, and transfer
commutes with base change since \(n\ge9\). This proves a direct sum
of restriction diagrams, also compatible with deck transformations.

A proper-stabilizer summand causes no obstruction in \eqref{eq:descent}.
Its components in \eqref{eq:proporbit} are indexed by \(G/(U+K)\),
each a copy of \(B_{U\cap K}\). If \(K\) is a line, at \(U=K\)
deck invariance selects a constant tuple of \(p\) copies of the same
class on \(B_K\). This is the unique possible original. After
subtraction the other line entries vanish, since their pullback to
\(B_0\times_B B_K\) simply repeats their class and the common value
is zero. If \(K=0\), the common pullback is fixed by all lines on
the first factor, hence is a constant tuple, with the same uniqueness.

\subsection{Background edges and faces}
Take a table on \(s\ge2\) lines. Its common vertex value is fixed
by two generating lines and extends over \(B\). Subtract such a lift.
A different lift changes only a restriction table from the original
base. Over \(R\) reflection separates the two remaining layers on
\(V_U^{\rm bg}\). The edge coefficient \(C\) has sign \(-1\) and
the face coefficient \(M_1\) has sign \(+1\), so
\begin{equation}\label{eq:splitF}
     (F^1 V_U^{\rm bg})_{(p)}
        \cong H^1(B_U;C)\oplus (M_1)_U .
\end{equation}
For an edge lift \(\widetilde e\) take
\((1-J)\widetilde e/2\). The expression kills the ambiguity in
the lift and is natural under pullback and deck transformations.
No identity \(J^2=1\) on the entire section space is needed.
Away from \(p\), pullback to \(B_0\) identifies each filtration
quotient with its group of invariants by averaging and the norm.
Taking invariants is then exact, so the same holds on the actual
groups. Two directions generate \(G\). Thus the kernel and table
cokernel under consideration are determined at \(p\). For the
kernel alone one direction already gives injectivity away from \(p\).

For the edge table the common restriction is a homomorphism
\(p\Lambda\to C^G\), since \(p\Lambda\) is central and the two
lines generate \(G\). Each value is a full norm by \eqref{eq:Ccohom}.
Choose norm preimages for the two generators and transfer the
resulting \(B_0\) cohomology class to \(B\). Its pullback is the
given homomorphism. After subtracting this lift, the remaining
restrictions are inflated from the line groups. The freedom left
on the original edge is \(H^1(G,C)\).

By \eqref{eq:cycles}, a line-stabilized orbit of cyclic orders
contributes one copy of \(F\) to \(H^1(G,C)\), restricting to its
constant vector on \(p\) pages of that line. To count these orbits,
an oriented cyclic successor commuting with the line permutes the
\(p\) line orbits in one cycle, and has \(p\) phases with nonzero
total shift. There are \((p-1)!\,p^{p-1}(p-1)\) choices. Divide
by reversal and by orbit size \(p\) to obtain \(c_p\).
The remaining edge restriction is therefore
\[
 \bigoplus_{H\in\cL} F^{c_p}\longrightarrow
       \bigoplus_{H\in S}(F^p)^{c_p},\qquad
        u_H\longmapsto u_H\otimes(1,\ldots,1)
                  \quad(H\in S).
\]
Unmeasured coordinates are killed. Deck invariance selects exactly
the constant vectors. The same kernel calculation works for
\(s=1\), since restriction zero implies zero on \(p\Lambda\).
A concrete hidden edge on an omitted line \(I\) is the connecting
class \(g\mapsto(e_g-e_0)\otimes v\) of the oriented orbit sum
\(v\in\mathcal W^G\) with stabilizer \(I\) on each order.
It is nonzero on \(I\). On any other line \(H\) an \(H\)-fixed
lift is \(\sum_{h\in H}e_h\otimes h c\) for one order \(c\) in
the orbit. Thus it vanishes on all measured lines.

For faces, each norm \((M_1)_H\to M_1\) is injective. The common
face value \(z\) is \(G\)-fixed and determines every entry, already
deck invariant. It descends exactly if it belongs to \(N_G M_1\).
In a summand \(R[G/I]\) the invariant generator is the sum of the
pages. The norm from \(I\) requires its coefficient to be divisible
by \(p\), and a norm from any other line has no such condition.
The full norm requires divisibility by \(p\). This gives the second
summand of \eqref{eq:tables}. On a free summand there is no defect.

These are statements about actual classes. For instance the hidden
edge lifts by \eqref{eq:splitF} and has order \(p\) there. An
\(R\)-localized restriction kernel killed by \(p\) lifts to the
integral kernel, since localization is exact and all components
away from \(p\) vanish. One may represent an edge by spheres on the
two parameter edges, filling the square by the crossed homomorphism
relation and correcting its face as in \eqref{eq:splitF}.
For an omitted \(I\) with \(a_p>0\), choose a page generator in
a summand \(R[G/I]\), clear denominators prime to \(p\), and multiply
by two to remove the shorter two-torsion in an integral tree lift.
The lift is \(I\)-fixed. On each measured cover use this same sphere
in a small face disc. The common image is a unit multiple at \(p\)
of the invariant page sum and fails the full norm condition.
Thus all the defects occur for actual families. Proper supports
cannot remove them by the diagram splitting. This proves
\eqref{eq:tables} and the background assertions.

\subsection{Returning classes in a prescribed table}
The full returning support has no vertex at this degree.
Its edge lattice is \(L\), and the face at \(p\) is the weight
\(n+1\) tree lattice on \(n\) letters. The unique repeated letter
moves freely, so the face module is free over \(RG\).
Reflection gives the same splitting as in \eqref{eq:splitF}.
Face tables descend uniquely. Subtract a common edge lift by
\(L^G=N_GL\) just as above. The remaining calculation is
\[
  H^1(G,L)\longrightarrow
       \bigoplus_{H\in\cL}H^1(H,L)^{G/H}.
\]
An induced augmentation block fills its one constant coordinate.
By \eqref{eq:graphgroups}, on each graph copy this is the inclusion
of the sum-zero subspace of \(F^{p+1}\). Its cokernel is \(F\),
so the total cokernel is \(F^p\).

We give the normalization in \eqref{eq:descent}.
Evaluate the residual cocycle at \(h\) for each line, obtaining
\(\delta_H\in\cT_H(L)^{G/H}\).
Write \(D_v,\kappa_H\) for \eqref{eq:twoiso} on \(L\) and reduce
\(\delta_H\) modulo the transverse norm. Then
\begin{equation}\label{eq:tableclass}
          \mathfrak o=\sum_{H\in\cL}
              \frac{\kappa_H D_v^{-1}\ol\delta_H}{\det(h,v)}
                                \quad\in K_p .
\end{equation}
For the sign, in a graph copy use a path \(\ell\) to a fixed
page \(y_H\). Its commutator is
\(Z=(h-1)((v-1)\ell+\gamma_v)\) and the parenthesized chain has
boundary \((v-1)y_H\). After applying \(D_v\), the fixed-page vector
is \(N_v y_H\) modulo \(p\), the all-ones vector.
On the other hand \([Z]_G\) is \(\det(h,v)\) times the oriented
generator. Formula \eqref{eq:tableclass} therefore adds the colour
coordinates on each graph copy, kills the original restriction
and is independent of the common lift and complementary vectors.
Replacing \(h\) by a nonzero multiple scales the cocycle value
in coinvariants and the determinant by the same factor.
This proves \eqref{eq:descent}.

For \(p=3\), the kernel, edge defect and face defect dimensions of
the background full-support test are respectively
\((12,24,18),(6,36,9),(0,48,0)\) for \(s=2,3,4\).
The obstruction group of a full-family table on all lines has
\(27\) elements. Even a table of zero classes can have representatives
which fail literal descent. Change the singularity motion by a small
contractible perturbation on just one of its sheets over a small
physical disc, away from the based parameter. The class remains
zero, but the motion fails pointwise deck invariance there.
Proposition~\ref{prop:analytic} gives the same distinction for the
solutions.

\section*{Scope and computational material}
\addcontentsline{toc}{section}{Scope and computational material}
The conclusions concern the reference component \eqref{eq:beta}, odd
prime \(p\), \(1<q<3\), and the uniform topologies in
Section~\ref{sec:main}. They impose no prescribed numerical bounds
on speed in either parameter, clearance, displacement or transport
of a whole family. The construction gives no guarantee that
the representatives meet any such prescribed bounds.
No claim is made here for composite indices, other monodromies or
arbitrary choices of a second period.
The uniform topology and the strong singularity condition are used
in Proposition~\ref{prop:analytic}.

The accompanying computational supplement specifies the nine-label
bases and integer certificates, a second reconstruction of the
change of root, input validation and auxiliary incidence-graph
checks. The programs, data files and transcripts are not included.
The proofs above are independent of numerical sampling
of the solutions. The matrices take homotopy coordinates of actual
boundary spheres as input. They cannot certify from vectors alone
that two spheres came from the same comparison data.

\clearpage
\subsection*{AI assistance}
\phantomsection\addcontentsline{toc}{subsection}{AI assistance}
OpenAI's ChatGPT and Codex generated most of the text and helped formulate arguments, develop and check proofs and counterexamples, design the exact computations and prepare the \LaTeX{} source. The author has checked and understood the overview and the statements of the main results but has not verified all the proofs. Automated calculations test specified finite identities. They do not certify the general proofs. The work has not undergone external peer review.

\end{document}


\thispagestyle{opening}
\begin{center}
{\small\sffamily\bfseries\color{teal} COMPUTATIONAL SUPPLEMENT\par}
\vspace{9pt}
{\LARGE\bfseries\color{ink}Exact checks for cyclic covers and extension\\[3pt]
of doubly periodic singular heat flows\par}
\vspace{10pt}
\byline
\end{center}
\rightsblock

\section{What the certificates test}
The accompanying paper treats \(G=\mathbb F_p^2\) and
\(k_\star=p^2+2p-5\). Its first background obstruction is read from
two actual boundary spheres built with the same three comparisons.
For \(p=3\), \(n=9\) and \(k_\star=10\), the computations below implement
the change of root, transfers and recovery formula using integer
arithmetic and reduction modulo three. The programs take homotopy
coordinates as input. They neither integrate the heat equation nor
infer a homotopy class from sampled temperatures.

\begin{center}
\begin{tabular}{@{}p{.56\linewidth}rr@{}}
\toprule
Object & Symbol & Dimension over \(\mathbb F_3\)\\
\midrule
Lowest rooted background trees modulo three & \(M\) & \(5040\)\\
Coinvariants for simultaneous translation & \(M_G\) & \(576\)\\
Full norm kernel in the coinvariants & \(\mathcal T_G(M)\) & \(25\)\\
Differences from a given triple of directions & \(\mathcal V\) & \(18\)\\
Variations at fixed original class & \(\mathcal U_0\) & \(15\)\\
Common transfer kernel & \(\mathcal K\) & \(3\)\\
\bottomrule
\end{tabular}
\end{center}

The tests use four omitted directions, six orders of the remaining
triple, six ordered pairs of distinct branches, and all \(27\)
obstruction coordinates. This gives \(3888\) cases, \(3744\) of
them nonzero. There are \(3^{15}\) possible differences for a fixed
pair and a fixed original class, and \(3^{591}\) projected functions
for a fixed class. These last counts follow from dimensions. They
are counts of projected data, with no finiteness assertion for
solutions or choices of relative homotopies.

\subsection{Scope of the computational checks}
This supplement reports the methods and results. The programs,
input arrays and transcripts named below are not included.
The recorded run used Python 3.12.16 with assertions enabled,
NumPy 2.3.5 and SciPy 1.17.0. The script \file{replay.py} checked
the manifest, ran all twelve checks and compared each output
with its transcript. The two computations of the branch readings
use different constructions and share the numerical witnesses.

\suphead{Integral change of root and four linear maps}
Encode the label \((i,j)\) by \(3i+j\). The four chosen generators
are \(3,1,4,5\), in that order. Use root zero. A coordinate of
\(M\) is a right-nested bracket on \(1,\ldots,8\) ending in \(1\),
in lexicographic order of the leading seven letters. Fix a generator
of the order-three term of \(\pi_{12}S^9\) throughout. The computations
are in these coordinates relative to the fixed generator.

\subsection{The two multilinear bases}
For the nine-letter returning lattice \(L_\Z\), use terminal zero,
so the basis size is \(8!=40320\). The input \file{examples/nine.npz}
contains an unsigned byte array \file{station} of size \(40320\times9\)
and \file{eta} of size \(3\times40320\).
Split \file{station} into triples of columns \((D_1,D_4,D_5)\) and
put \(D_3=0\). The rows of \(\eta\) are translation invariant modulo
three. Section~\ref{sec:splitS} explains how to check their normalization.
The two arrays serve as witnesses. The tests check their
identities without searching for a basis.

For the shortest background tree, expand the eight-letter brackets
in odd tensor words, prepend zero and view the nine-letter word
cyclically. Translate all nine labels and rotate zero to the front.
Retain the words with terminal one. This recovers the entire action
on the \(5040\) root coordinates, including the contributions in
which the translated root changes. The program \file{nine.py}
verifies the \(81\) integral composition laws. In the notation of
the paper the formula uses
\[
 0\longrightarrow A_\Z\xrightarrow{\iota}
      P^\circ_\Z\xrightarrow{\partial} L_\Z\longrightarrow0,
 \qquad \partial(q)=\sum_i[x_i,q_i] .
\]
Let \(e_0\) retain only the root-zero component. The matrix
\[
       \beta_*=\frac{\widetilde\eta\,\partial e_0 N_G\iota}{3}
                                                       \pmod3
\]
is formed with the integer representatives of \(\eta\) in the input array.
Divisibility is checked before reduction. On \(\mathcal K\) it reads
the three coordinates. The computation uses \file{probe9.npz} as a separate
copy of this matrix for comparison.

\subsection{Line quotients}
For \(H=\langle h\rangle\) take the first other generator \(v\)
in the stated order. Put \(X_h=h-1,\ N_h=1+h+h^2\).
Modulo three \(X_h^2=N_h\), and their ranks are \(3348,1674\).
There are \(1674\) blocks of length three and \(18\) of length one.
The inclusion \(\ker X_h/\im N_h\to\ker N_h/\im X_h\)
is an isomorphism. Choose representative columns \(W_h\) and rows
\(\pi_h\) by elimination. They satisfy
\[
       X_hW_h=0,\qquad\pi_h X_h=0,\qquad\pi_hW_h=1_{18}.
\]
The transverse operator \(Y_h=\pi_h(v-1)W_h\) has ranks
\(\rk Y_h=11,\ \rk Y_h^2=4\), giving three blocks of length two
and four of length three.

\suphead{Constructing the two branch readings}\label{sec:splitS}
Solve the following small system, with every operation in \(\mathbb F_3\),
\begin{equation}\label{eq:matrixS}
 L_hY_h=\beta_* W_h,\qquad
       R_h=-\det(h,v)^{-1}L_h\pi_h N_v .
\end{equation}
Indeed \(\ker Y_h\subset\im Y_h\) and the invariant rows kill
the image. Also \(L_hY_h^2=0\). On the transferred difference
this implements passage modulo the transverse norm followed by
inversion of the power \(Y_h^{p-2}\) and the identification with
the original kernel. The array keys \file{W3}, \file{pi3},
\file{theta3}, \file{Y3}, \file{R3} in \file{decoders.npz}
mean \(W_3,\pi_3,L_3,Y_3,R_3\). Other suffixes follow the same
rule. Each \(R_h\) has rank three and size \(3\times5040\).

\subsection{Integral lifts on each measured line}
For each omission \(h\) choose \(v\) as before. In the returning
lattice form three columns
\[
                Z=(h-1)(v-1)(D_v-D_h)/9 .
\]
The programs check exact divisibility by nine, the two vanishing
norms, and \(\eta Z=\det(h,v)1_3\) modulo three. The last identity
exhibits a basis for the three-dimensional simultaneous kernel.
Peeling the first letter provides an integral lift
\(\partial\xi_0=Z\). Both \(N_h\xi_0\) and \(N_v\xi_0\) are
background trees, and \(\beta_*\) reads the same normalized columns
on their root-zero presentations.

For \(s=1,2\), set \(\ell=h+sv\), let \(w\) be the fixed generator
of the line of \(\ell\), and compute
\[
 D_s^\circ=
   \frac{h(v^s-1)(D_v-D_h)-(\ell-1)(D_w-D_h)}9.
\]
Here group-ring powers denote translations. The integral equations
for the norm of \(D_s^\circ\) and the polynomial difference quotient
in the omitted-direction construction of the paper produce
\(t_s\) with \((\ell-1)t_s=(v+2v^2)Z\bmod3\).
If \(\widetilde t_s\) is its peeled lift, use
\(u_\ell=(\ell-1)\widetilde t_s\bmod3\),
\(u_{2\ell}=(1+\ell)u_\ell\), and \(u_v=u_{2v}=u_0=0\).
The file \file{splits.npz} contains these cochain witnesses as
\file{t1_3}, \file{t2_3} and the corresponding keys for the other
omissions, along with the root and correction columns.

\subsection{Evaluating the triangle}
For generators \(h_i,h_j,h_l\), put \(c_i=\det(h_j,h_l)\)
and cycle the indices. With \(P=-c_i h_i,\ Q=-c_j h_j,\ S=-c_l h_l\)
the boundary at \(r\), for zero constant term, is represented by
\[
          u_{rP}+P^r u_{rQ}+(P+Q)^r u_{rS}.
\]
The computation in \file{splits.py} uses all \(9!=362880\) tensor
words. It verifies cyclic invariance, extracts root zero and terminal
one, and expands back. The arrays \file{D5} and \file{E5} in
\file{profiles.npz}, for example, are the branch-one and branch-two
differences from zero when direction \(5\) is omitted. These arrays
are distinct from the input \(D_h\) above.

\suphead{A worked example and a false reading}
For \((h_i,h_j,h_l)=(3,1,4)\) the coefficients are
\((c_i,c_j,c_l)=(2,2,1)\). The page of direction \(a\) is
\(b_a=\det(h_a,g)\). Since \(c_ic_jc_l=1\) here,
the branch rule is \(b_l=b_i+b_j+r\) in \(\mathbb F_3\).
The entries below give \(b_l\) for the same \(ij\) page pair as
the branch varies.

\begin{center}
\begin{tikzpicture}[x=6.6mm,y=6.6mm]
\foreach \r in {0,1,2}{
\begin{scope}[xshift=\r*42mm]
\node[font=\small\bfseries,text=ink] at (1.5,4.32) {Branch \(r=\r\)};
\node[font=\small,text=muted] at (-.65,3.52) {\(b_i\backslash b_j\)};
\foreach \a in {0,1,2}{
 \node[font=\small,text=muted] at (\a+.5,3.52) {\(\a\)};
 \node[font=\small,text=muted] at (-.65,2.5-\a) {\(\a\)};
 \foreach \b in {0,1,2}{
   \pgfmathtruncatemacro{\vnum}{mod(\r+\a+\b,3)}
   \ifnum\vnum=0\def\cellcol{teal!8}\fi
   \ifnum\vnum=1\def\cellcol{teal!20}\fi
   \ifnum\vnum=2\def\cellcol{teal!36}\fi
   \filldraw[draw=white,fill=\cellcol] (\b,2-\a) rectangle ++(1,1);
   \node[text=ink] at (\b+.5,2.5-\a) {\(\vnum\)};
 }
}
\draw[warm,line width=1pt] (0,2) rectangle ++(1,1);
\end{scope}}
\end{tikzpicture}
\end{center}
The outlined pair \((0,0)\) meets the three different pages in the
third direction. All branches use the same comparison on each fixed
pair of pages. Their triangle interiors may differ.

\subsection{Directional factors}
Let \(\Delta\) be the branch-one sphere minus the branch-zero sphere.
Each factor multiplies \(x\in\mathbb F_3^3\). The last column gives the
row support sizes of the omitted direction's matrix.
\begin{center}
\begin{tabular}{@{}ccrrrrl@{}}
\toprule
Omission & Triple & \(R_3\)&\(R_1\)&\(R_4\)&\(R_5\)& Row support sizes\\
\midrule
\(3\)&\((1,4,5)\)&0&2&2&1& \(1252,\ 2501,\ 2409\)\\
\(1\)&\((3,4,5)\)&2&0&2&2& \(2917,\ 2981,\ 2470\)\\
\(4\)&\((3,1,5)\)&1&2&0&2& \(2065,\ 1207,\ 1788\)\\
\(5\)&\((3,1,4)\)&1&1&2&0& \(2575,\ 2333,\ 2385\)\\
\bottomrule
\end{tabular}
\end{center}
Taking \(x=(1,0,0)^{\mathsf T}\) in the last row gives
\(R_3\Delta=R_1\Delta=x,\ R_4\Delta=2x,\ R_5\Delta=0\).
Direct substitution gives \(\beta_*\Delta=(0,0,2)^{\mathsf T}\).
The probe \(\beta_*\) requires a class in the common kernel.
For a branch difference use \eqref{eq:matrixS}.

\subsection{Result for the example}
For the zero sphere and the first column of \file{D5},
\file{read9.py} returned \verb|[1, 0, 0]|. The calculation recorded
all six branch pairs per row in \file{pair_readings.tsv}.

\subsection{A change of root at weight ten}
The file \file{roots.py} also tests integral changes of root in
the higher lattice \(M_1\) of rank \(3024000\). It re-expands \(144\)
translated columns. For the two inverse checks below, translate by
\(1\), read at root \(0\) and use the smallest singleton as terminal
letter. Both expansions mix the types of repeated letters.
\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
Input & Tensors & Coordinates & Two pairs & Signed example\\
\midrule
\(1131456782\) & \(896\)&\(27\)&\(24\)& \(+6875221413\)\\
\(1133456782\) & \(640\)&\(11\)&\(10\)& \(-6873541112\)\\
\bottomrule
\end{tabular}
\end{center}
The fourth column counts coordinates with two different doubled letters.
The last column gives a word with coefficient \(+1\) or \(-1\).

\suphead{Alternative implementation and input limitations}
\subsection{Two reconstructions}
The main calculation in \file{nine.py} acts on all \(8!\) cyclic
words with the zero label distinguished. The separate implementation
in \file{independent.py} imports none of the other check programs.
It expands odd brackets recursively and selects words in which the
translated zero has predecessor one. A permutation rank restores the
row number. For a peeled lift it reads only the slice translated to
root zero. Page intersections determine the three steps directly
for each of the \(27\) page triples, without using the formula for
\(P,Q,S\). It checks \(81\) integral group laws, reconstructs the
\(60480\) matrix entries in \eqref{eq:matrixS}, and verifies all
\(3888\) readings against the signs from the page labels. It uses
the same quotient and lift witnesses and does not search for
another set of them.

\subsection{Ranks and negative controls}
Eliminating the columns of \(g-1\) for \(g=3,1\) gives rank \(4464\).
The quotient has dimension \(576\) and the full norm has rank \(551\).
Modulo those relations, the columns \(W_h\) of any one, two, three
or all four directions span dimensions \(7,11,15,19\), respectively.
The three chosen lines and their three representative differences
span dimension \(18\). With all four sets of differences the dimension
is \(25\). The four complete transfers together have ranks \(16,22\)
on the columns without and with the differences. Adding \(\beta_*\)
raises the latter rank to \(25\). The four \(R_h\)'s together have
rank \(6\) on the difference columns. These test distinct maps.

In the fixed-two-edge counterexample of the paper, take \(h=1\)
and the rooted word \(45378621\) at zero-based index \(1721\).
For its unit column \(z\), the vectors \(w=(h-1)z\) and
\((h-1)w\) have support sizes \(2,66\). The vectors \(w,hw,h^2w\)
are distinct although all vanish in coinvariants. The independent
program checks the resulting three different requirements on the
third edge. Another check in \file{profiles.py} finds a nonzero
translated difference with support size \(33\) and zero projection.

\subsection{Input validation}
The method \verb|Decoder.recover(triple,s,t,sphere_s,sphere_t)|
takes three distinct line codes, two distinct branch numbers from
\(0,1,2\), and two integer vectors of length \(5040\).
It checks the norm, external transfer and directional consistency
of their difference. Converting the vector to a NumPy array before
checking the entry types can hide a Boolean among integers or
cause rejection of an integer such as \(10^{50}\) when NumPy
selects an object type. A NumPy time interval can also pass the
\file{numbers.Integral} test. The decoder rejects Python and
NumPy Booleans and \file{np.timedelta64} values before conversion in
line codes, branch numbers and sphere coordinates. It reduces each
integer coordinate modulo three before casting. The independent
column check applies the same exclusions.

The tests in \file{profiles.py} include \(648\) recoveries and \(19\)
rejections. The separate suite in \file{typed_inputs.py} tests eleven
invalid and three valid complete calls. Four invalid calls use a
nanosecond as a branch number, a line code or a coordinate, or a day
as a coordinate. All four raise \file{ValueError}. Adding the same
large integers to both inputs still gives the expected nonzero result.
If the caller has already converted a value to an integer, its original
type cannot be recovered. Passing the checks does not establish
a common geometric origin of the two spheres or continuity of an
interior.

\suphead{Other checks and interpretation}
\subsection{Lattices and the intermediate degree}
The file \file{band.py} tests the weight ranges and exact rational
trace differences for odd primes through \(53\), and the full Lie
ranks through \(17\). At \(p=5\) it examines all \(5604\) partitions
of \(30\). Only \((30)\) and \((6,6,6,6,6)\) pass the coproduct
coefficient test. The induced augmentation multiplicity is \(345000\)
per line. At \(p=3\) and weight \(10\) the rank is \(3024000\),
the trace of a nontrivial translation \(27\), and the number of free
copies \(335988\).

The file \file{flags.py} enumerates the \(21147\) partitions on nine
labels and retains flags fixed at every vertex by the line generated
by \(1\). In the full-support bar complex of weight \(10\) it verifies
the integral square-zero and equivariance identities on \(91509\)
nonzero differential entries. Over both \(\mathbb F_3\) and
\(\mathbb F_{1009}\) the nonzero homology ranks are \(675,6\) at
indices \(8,10\). The six-dimensional term consists of pure marks
with disconnected join. The connected restriction in the paper
excludes it. The file \file{twist.py} checks the twisted cyclic
signs and all \(15625\) phase choices for one six-letter pattern
at \(p=5\). The tensor diagonal is taken on homogeneous inputs and
extended linearly by weight.

The file \file{return9.py} constructs the two terminal-zero
translation matrices on \(40320\) rows, verifies the invariance of
\(\eta\) and checks \(48\) integral principal differences for
opposite line contributions. The file \file{return_edges.npz} stores
these witnesses and the local lifts. Among the \(27^4=531441\)
tables formed by these four triples of coordinates, \(19683\)
have zero sum and \(511758\) have nonzero descent obstruction.
This is a test of a family of tables in degree \(9\). The first
returning kernel is in degree \(8\), and the first background
kernel in degree \(10\).

\subsection{Auxiliary graph signs}
The program \file{odd.py} works on one incidence-graph cycle lattice.
Fix one excluded direction. For each of the \(\binom p3\) triples
of remaining directions and each unordered pair of branches it
checks the integral collection formula and the signed page moments
after division by \(p\). The counts are
\[
\begin{array}{c|rrrrr|r}
 p&3&5&7&11&13&\text{total}\\\hline
 \text{branch pairs}&3&100&735&9075&22308&32221 .
\end{array}
\]
These are auxiliary graph checks. The \(5040\)-row calculation uses
actual nine-label configuration coefficients. No full configuration
matrix for the larger primes is required or claimed.

\subsection{AI assistance}
OpenAI's ChatGPT and Codex generated most of the text and helped formulate arguments, develop and check proofs and counterexamples, design the exact computations and prepare the \LaTeX{} source. The author has checked and understood the overview and the statements of the main results but has not verified all the proofs. Automated calculations test specified finite identities. They do not certify the general proofs. The work has not undergone external peer review.